\documentclass[11pt,letterpaper]{article}
\usepackage[textwidth=6.50in,textheight=9.07in,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype,fancyhdr}
\usepackage[unicode,colorlinks,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\hypersetup{pdftitle={Log-Convexity of Normalized Complex Gaussian Moments and the Permanent Conjectures of Pate and Yuan--Parrilo},pdfauthor={Qian Peng and Peiwei Wu}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\numberwithin{equation}{section}
\DeclareMathOperator{\per}{per}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\diag}{diag}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\one}{\mathbf 1}
\newcommand{\V}{\mathcal V}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\ps}{\psi'(1+s)}
\title{Log-Convexity of Normalized Complex Gaussian Moments and the Permanent Conjectures of Pate and Yuan--Parrilo}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{December 14, 2026; expanded December 18, 2026}

\begin{document}
\maketitle

\begin{abstract}
Let \(f\) be a product of \(m\) nonzero complex linear forms and let
\(Z\) be a standard complex Gaussian vector. We prove that
\(\E|f(Z)|^{2s}/\Gamma(1+s)^m\) is log-convex throughout its real
interval of integrability. Its logarithm has positive second derivative
unless the forms are pairwise orthogonal. At integer exponents this
proves Pate's conjecture on permanents of Kronecker products with an
all-ones matrix. Taking roots gives the upper bound conjectured by
Yuan and Parrilo for positive semidefinite permanents in terms of a
maximum on the complex sphere. We also give a direct resolvent proof
of the upper bound. For positive exponents a complex gradient test
and a one-dimensional gamma equation give a quantitative curvature
bound along every positive ray, with a separate inverse-moment term
for each form. For negative exponents we use conditional variances
in a determinant integral. At full rank the normalized moment extends
to an entire function that is positive and log-convex on the real line.
\end{abstract}

\section{Introduction and main results}\label{sec:intro}

Let \(M=(v_i^*v_j)_{i,j=1}^m\) be a complex Hermitian positive
semidefinite matrix of order \(m\ge1\). Write
\(P=\per(M)=\sum_{\sigma\in S_m}\prod_i M_{i,\sigma(i)}\) and let
\(J_k\) denote the \(k\times k\) all-ones matrix. How does the
permanent change when each vector is repeated \(k\) times? As
recorded by F.~Zhang~\cite{FZhang}, Section~7, equation~(19),
Pate~\cite{Pate} proved the case \(k=2\) in 1984 and proposed
the general inequality
\begin{equation}\label{eq:pate}
 \per(J_k\otimes M)\ \ge\ (k!)^m P^k,\qquad k=1,2,\ldots .
\end{equation}
The factor \((k!)^m\) is exact for orthogonal vectors. Within each
of the \(m\) groups of copies one can match the rows to the columns
in \(k!\) ways. For general Gram matrices the remaining permutations
can have either sign in their real parts. Even with unit vectors, a
cycle of length three can contribute negatively.

There is a natural continuous parameter in this question. Take the
span of the vectors to be \(\C^d\), where \(d=\rank M\), and put
\begin{equation}\label{eq:setup}
 f(z)=\prod_{i=1}^m v_i^*z,\qquad
 Q_s=\frac{\E |f(Z)|^{2s}}{\Gamma(1+s)^m}\quad(s>0),\qquad Q_0=1.
\end{equation}
Here \(Z\) has density \(\pi^{-d}\exp(-\norm{z}^2)\) with respect to
real volume. Projection of a standard Gaussian onto a complex subspace
is standard there, so the same formulas apply in any larger ambient
space. We take the zero matrix to be represented by zero vectors in
\(\C\). At integers \(Q_k\) is precisely the left side of
\eqref{eq:pate} divided by \((k!)^m\), and \(Q_1=P\).

For nonzero forms put \(L(s)=\log Q_s\). The difficulty with using
H\"older's inequality in \eqref{eq:setup} is the denominator. Writing
\(\psi=(\log\Gamma)'\) and \(E_s\) for expectation under the probability
measure
\[
 \dd\mu_s(z)=\frac{|f(z)|^{2s}}{\E|f(Z)|^{2s}}\,
             \pi^{-d}e^{-\norm{z}^2}\dd z ,
\]
we have
\begin{equation}\label{eq:curv}
 L''(s)=\Var_{\mu_s}(\log|f|^2)-m\ps .
\end{equation}
Two logarithmic derivatives of the gamma integral identify \(\ps\)
as the variance of the logarithm of a gamma variable of shape
\(1+s\). Thus the required lower bound is the full variance of a
sum of \(m\) independent such logarithms. We recover it one
factor at a time, with a positive remainder for each factor that
interacts with another.

\subsection{The two permanent problems}

The corresponding maximum on the sphere is
\begin{equation}\label{eq:R}
 R(M)=\max_{\norm{z}^2=m}\prod_{i=1}^m|v_i^*z|^2 .
\end{equation}
The Gram matrix determines the family up to an isometry of its span.
Projection onto that span preserves every form, and rescaling a
nonzero projection to the original radius can only increase the
product. Thus \(R(M)\) is intrinsic. Yuan and Parrilo~\cite{YP}
related the optimization problem \eqref{eq:R} to the approximation
of positive semidefinite permanents. Their Conjecture~5.1 reads
\begin{equation}\label{eq:sandwich}
 \frac{m!}{m^m}R(M)\ \le\ P\ \le\ R(M).
\end{equation}
The lower bound follows from their Lemma~4.3. The part we prove
is the upper bound. Their Conjecture~5.2 is Pate's
inequality \eqref{eq:pate}, with the tensor factors interchanged.
We use the numbering of the preprint in~\cite{YP}. They showed
that Pate's inequality implies the upper bound by taking
\(k\)-th roots. We give the limit argument in Section~\ref{sec:consequences}
and a direct proof of the upper bound in Section~\ref{sec:resolvent}.

For context, the permanent analogue of Hadamard's inequality due to
Marcus~\cite{Marcus63} gives \(P\ge\prod_i M_{ii}\). In particular the
target in the upper half of \eqref{eq:sandwich} retains information
lost by comparing the sphere maximum with the product of squared
lengths. The broader tensor conjecture of Liang, So and
Zhang~\cite{ZLS} (pp.~840--844) asks, for positive semidefinite
\(A,B\) of orders \(n,m\), whether
\begin{equation}\label{eq:LSZ}
 \per(A\otimes B)\ \ge\ \per(A)^m\per(B)^n .
\end{equation}
Marcus~\cite{Marcus66} and Ando~\cite{Ando} obtained bounds with
factors \((n!)^{-m}(m!)^{-n}\) and
\(\max\{(n!)^{-m},(m!)^{-n}\}\), respectively, multiplying the
right side. Brualdi~\cite[Theorem~3.1]{Brualdi} proved \eqref{eq:LSZ} for
entrywise nonnegative matrices. Taking \(A=J_k\) gives
\eqref{eq:pate} in that case. More generally, a positive semidefinite
rank-one factor with positive diagonal is diagonally congruent to
\(J_k\), and the scaling cancels in \eqref{eq:LSZ}. Our result
settles this specialization. For comparison, Eriksson reports
\eqref{eq:LSZ} for orders \(2,m\) and \(3,3\)~\cite{ErikssonTwo,ErikssonThree},
and Wu and Peng~\cite[Theorem~4]{WuPeng} treat two factors of ranks
at most two. We do not prove \eqref{eq:LSZ} for arbitrary factors.

In \eqref{eq:pate}, Pate's proof~\cite{Pate} fixes the replication
number \(k=2\) and allows any Gram matrix order \(m\). The case
of order \(m=2\) with arbitrary \(k\) is recorded in~\cite{ZLS}
(pp.~840--844). For rank-one \(M\) with positive diagonal,
\eqref{eq:pate} reduces to
\((mk)!\ge(k!)^m(m!)^k\), also a consequence of Brualdi's inequality.
Chalmers~\cite{Chalmers} proved \eqref{eq:pate} in order three.
Eriksson reports another order-three proof~\cite[Theorem~1.1]{ErikssonTwo}
and a Stieltjes moment representation in that order~\cite[Theorem~1.1]{ErikssonMoments}.
A separate order-four argument appears in~\cite{FourForms}.
A Stieltjes representation for the integer sequence gives all
adjacent midpoint inequalities by Cauchy--Schwarz. In the range
\(2d\le m+1\), Eriksson~\cite[Theorem~1.7]{ErikssonPolar} obtains such a
representation from the radial factor alone.

Wu and Peng~\cite{WuPeng}, Theorems~2 and~3, proved the successive
inequality \(Q_{k+1}\ge P Q_k\) and the sphere bound through rank
seven, and \(L''(s)\ge0\) for \(s\ge18m\) in arbitrary rank. They
also obtained real log-convexity for \(2d\le m+1\). Their proof
already uses the complex gradient test for variance and the
individual inverse moments; see (V1)--(V4) and (V11) there. The
test field used for (V1) involves second inverse moments, which
need not be finite for \(s\le1\). We instead solve the test problem
for each independent factor exactly and estimate the change caused
by all the other factors together.
Eriksson~\cite{ErikssonMoments}, Theorem~1.4, expresses the continuous
problem for positive definite matrices as a comparison of variances
in polar coordinates. Our result gives the minimum asked for in
Open Problem~3 there, by working instead on the Gaussian space of
the original factors. We do not assume or prove a general Stieltjes
representation.

The Gaussian correlation inequality of Barthe and Cordero-Erausquin
\cite{BCE} gives, for positive diagonal, \(Q_s\ge (\prod_i M_{ii})^s\)
for \(s\ge0\). This compares the logarithm with its tangent at zero.
For Pate's inequality we need the secant through zero and one;
for log-convexity we must control the variance at every tilt.
The comparison with independent factors has to survive the change
of measure, including near intersections of their zero sets.

\subsection{Curvature}

For nonzero \(v_i\), set
\begin{equation}\label{eq:deficits}
 X_i=\frac{v_i^* Z}{\norm{v_i}},\qquad
 D_i(s)=1-sE_s|X_i|^{-2},\qquad D(s)=\sum_{i=1}^m D_i(s).
\end{equation}
For an isolated orthogonal direction, \(|X_i|^2\) has the gamma
law of shape \(1+s\) under \(\mu_s\), so \(D_i(s)=0\). In general
these deficits measure the change of a single inverse moment under
the influence of the other factors. Define
\begin{equation}\label{eq:coefficient}
 \kappa(s)=\frac{1}{4(1+s+s^2)} .
\end{equation}

\begin{theorem}[Real log-convexity and quantitative curvature]\label{th:curv}
Let \(m,d\ge1\) and \(v_1,\ldots,v_m\in\C^d\) be nonzero.
For every \(s>0\), each \(D_i(s)\) is nonnegative and is positive
exactly when \(v_i^*v_j\ne0\) for some \(j\ne i\).
The function \(L\) is continuous and convex on \([0,\infty)\)
and smooth on \((0,\infty)\). More precisely,
\begin{equation}\label{eq:high}
 L''(s)\ge\kappa(s)D(s)\ge0\qquad(s>0).
\end{equation}
If \(M\) is nondiagonal, both inequalities are strict, so \(L''(s)>0\)
for every \(s>0\). If \(M\) is diagonal, \(L\) is affine.
\end{theorem}

\begin{remark}[The scale at the origin]
For two coincident unit vectors in \(\C\), the tilted squared radius
has shape \(1+2s\). Thus \(D(s)=1\) and
\[
 L''(s)=4\psi'(1+2s)-2\psi'(1+s)\ \longrightarrow\ \pi^2/3.
\]
Since \(\psi'(x)<2\) for \(x>1\) by the series in
Appendix~\ref{sec:exact}, at \(s=1/10\) we get \(L''(s)<8<25/3=D(s)/(12s^2)\).
No constant \(c>0\) can therefore give \(L''(s)\ge cD(s)/s^2\)
throughout the positive half-line. Even a fixed positive definite
pair with squared correlation \(1/2\) rules out such a constant.
We give a rational separation at \(s=1/100\) in Appendix~\ref{sec:pair}.
\end{remark}

\subsection{Consequences and extensions}

\begin{theorem}[Pate's power inequality and the Yuan--Parrilo sphere bound]\label{th:per}
Let \(M\) be any complex Hermitian positive semidefinite matrix of
order \(m\ge1\), of arbitrary rank. Zero diagonal entries, repeated
rows and linear dependencies are allowed. For all integers \(k\ge1\),
\begin{equation}\label{eq:ints}
 Q_k=\frac{\per(J_k\otimes M)}{(k!)^m},\qquad
 Q_{k-1}Q_{k+1}\ge Q_k^2,\qquad
 \per(J_k\otimes M)\ge(k!)^m P^k .
\end{equation}
For real \(x,y,s\ge0\) and \(t\ge1\),
\begin{equation}\label{eq:real}
 Q_{x+y}\ge Q_xQ_y,\qquad Q_{s+1}\ge P Q_s,\qquad Q_t\ge P^t .
\end{equation}
Both bounds in \eqref{eq:sandwich} hold. For positive diagonal,
\begin{equation}\label{eq:strong}
 \frac{Q_{s+1}}{Q_s}\ge\frac{Q_2}{P}\quad(s\ge1),\qquad
 R(M)\ge\frac{Q_2}{P}\ge P.
\end{equation}

If a diagonal entry vanishes, equality holds in all comparisons
that do not involve ratios. For positive diagonal the lower bound in
\eqref{eq:sandwich} is an equality exactly in rank one. For invertible
diagonal \(M\) all other comparisons are equalities. For nondiagonal \(M\)
with positive diagonal, every midpoint comparison is strict, the
power inequality is strict for \(k>1\), and the three comparisons
in \eqref{eq:real} are strict precisely for \(xy>0\), \(s>0\) and
\(t>1\), respectively. In this case \(R(M)>Q_2/P>P\), and the
first inequality in \eqref{eq:strong} is strict exactly for \(s>1\).
\end{theorem}

The argument can assign a separate gamma law to each factor.
For fixed \(\alpha_i>0\) put \(s_i=t\alpha_i\) and
\[
 L_\alpha(t)=\log\frac{\E\prod_i|v_i^*Z|^{2t\alpha_i}}
                          {\prod_i\Gamma(1+t\alpha_i)} .
\]
Write \(E_\alpha\) for the expectation with the numerator's product
as weight at \(t\), normalized to mass one.

\begin{theorem}[Fixed positive rays]\label{th:ray}
For nonzero \(v_i\), \(L_\alpha\) is convex on \([0,\infty)\).
At every \(t>0\) it satisfies
\begin{equation}\label{eq:ray}
 L_\alpha''(t)\ \ge\ \sum_i\alpha_i^2\kappa(s_i)
       \bigl(1-s_i E_\alpha|X_i|^{-2}\bigr)\ \ge\ 0 .
\end{equation}
The summand for \(i\) is positive exactly when \(v_i\) has a
nonorthogonal partner. Both inequalities are strict for nondiagonal
\(M\); otherwise \(L_\alpha\) is affine.
\end{theorem}

This asserts convexity along rays from the origin. In fact, for
two coincident unit factors the function of separate exponents
\(a,b\) is \(\log\Gamma(1+a+b)-\log\Gamma(1+a)-\log\Gamma(1+b)\).
Its second derivative in direction \((1,-1)\) is negative.

Our next result estimates a first derivative directly. Here
\(E_0\) denotes expectation for a single reference variable \(U\)
with density \(u^s e^{-u}/\Gamma(1+s)\), and \(u_i=|X_i|^2\).
The reference law depends on \(s\). Put
\begin{equation}\label{eq:gapdef}
 g_M(b)=m E_0(U+b)^{-2}-\sum_{i=1}^m E_s(u_i+b)^{-2},
 \qquad b>0 .
\end{equation}

\begin{theorem}[Slope bound by matrix resolvents]\label{th:slope}
For every positive-diagonal complex Hermitian positive semidefinite
\(M\) and \(s>0\), \(L'(s)\le\log R(M)\). More precisely,
\begin{equation}\label{eq:slope}
 \log R(M)-L'(s)\ \ge\
 \int_0^\infty\frac{b\,g_M(b)}{2s+2b+1}\dd b\ \ge\
 \frac{1}{2s+3}\int_1^2 g_M(b)\dd b\ \ge\ 0 .
\end{equation}
Both integrals are positive for nondiagonal \(M\), including singular
matrices. Consequently
\begin{equation}\label{eq:upper}
 Q_b\le R(M)^{b-a}Q_a\qquad(0\le a\le b).
\end{equation}
For \(a<b\) equality holds exactly for diagonal \(M\), which also
gives equality in the slope bound. In particular \(P\le R(M)\).
\end{theorem}

There is a second convexity mechanism on the negative side of zero.
For \(\varnothing\ne S\subseteq\{1,\ldots,m\}\) let \(r(S)\) be the
dimension of the span of the \(v_i\) with \(i\in S\), and set
\[
 t_* = \min_{S\ne\varnothing}\frac{r(S)}{\sum_{i\in S}\alpha_i} .
\]

\begin{theorem}[Negative powers and inversion]\label{th:dual}
For nonzero forms the Gaussian integral defining \(L_\alpha(t)\) is
finite precisely for \(t>-t_*\). On this interval \(L_\alpha\) is
real analytic and convex, with strictly positive second derivative
everywhere unless \(M\) is diagonal. For equal unit weights and
\(M>0\), the normalized moment \(Q_s(M)\) extends to an entire function
of \(s\) satisfying
\begin{equation}\label{eq:dual}
 Q_s(M)=(\det M)^{-1} Q_{-1-s}(M^{-1}).
\end{equation}
It is positive and log-convex on the whole real line, with the same
strictness criterion. For \(s\le-1\) this refers to the continuation,
not a convergent Gaussian integral.
\end{theorem}

\subsection{Overview of the proof}

A variance test by the adjoint of the complex gradient produces a
linear solution operator \(S\) on the tilted space. Linearity lets us
separate the sources \(A_i=1/\overline{X_i}\) while keeping the
full gradient in the other slot of the pairing. This distinction
matters even for two proportional factors, whose derivatives live in
the same direction.

For equal exponents, fix one unit factor \(X\), write \(u=|X|^2\)
and \(f=Xg\). For an independent factor the solution is \(U_0=X\beta(u)\), where
\(\beta\) solves a first-order equation for the gamma law. The
remaining factors enter its equation only through \(r=sXg_X/g\).
They change the solution to \(SA=U_0-w\). The change in the variance
test contains an interaction with \(\bar r\) and the full energy
\([w,w]\), including the derivative of \(w\). We use that derivative
to pay for differentiating a multiplier \(q=s(1/a-2)_+\), where
\(a=-su\beta'\). This choice minimizes the pointwise cost before
differentiation.

Two integrations by parts convert the remaining error to a radial
coefficient \(J(u)\) paired with \(\re r\). At small exponents we
retain a quadratic term in the radial derivative to obtain the same
coefficient \eqref{eq:coefficient} on both sides of \(s=1\).
Although \(\re r\) can change sign on a circle,
the circular means of \(|g|^{2s}\) increase. This supplies the sign
after averaging, with no restriction on the phases of the forms.

Sections~\ref{sec:variance}--\ref{sec:margin} implement this
comparison for all positive rays at once. Section~\ref{sec:consequences}
deduces the permanent inequalities and their weighted sphere analogue.
The independent argument
in Section~\ref{sec:resolvent} begins with Hadamard's three-lines theorem.
It trades a spherical maximum for a quadratic form of a matrix
logarithm. Subtracting the resolvent equation for independent
coordinates gives a scalar differential inequality with a
nonnegative right side. Section~\ref{sec:negative} treats negative
powers by conditioning on all but one variable in a determinant
integral. Inverting those variables gives \eqref{eq:dual} and a
reciprocity law for representing measures when they exist.
Appendices~\ref{sec:center} and~\ref{sec:exact} give a finite-dimensional
proof at \(k=2\) and exact examples.

\section{A variance test and the contribution of a single factor}\label{sec:variance}

We prove Theorems~\ref{th:curv} and~\ref{th:ray} together. Scaling
the forms leaves the tilted law and deficits unchanged and adds a
linear function to \(L_\alpha\), so take \(\norm{v_i}=1\). Fix
\(t>0\) and \(s_i=t\alpha_i>0\). Write \(\mu,E\) for the probability
law and expectation with Gaussian weight \(\prod_i|X_i|^{2s_i}\). Put
\[
 \Omega=\{z\in\C^d:f(z)\ne0\},\qquad
 Y=\sum_i\alpha_i\log|X_i|^2\quad\text{on }\Omega .
\]
The exceptional set is a finite union of proper complex hyperplanes
and has zero Gaussian measure. On any compact subinterval of
\(t>0\), for each integer \(j\ge0\), the function
\(x^t|\log x|^j\) is uniformly bounded on \(0<x\le1\) and is bounded
by a fixed polynomial in \(x\) for \(x\ge1\). Applying these estimates
to \(x=e^Y\), which has at most polynomial growth, gives
\begin{equation}\label{eq:rayvar}
 L_\alpha''(t)=\Var_\mu Y-\sum_i\alpha_i^2\psi'(1+s_i).
\end{equation}
This includes \eqref{eq:curv} when all \(\alpha_i=1\).

\subsection{The form domain}

For a hyperplane \(H\) occurring in the product let
\(p_H=\sum_{j:\,\ker X_j=H}s_j\), using \(X_j\) also for the
linear form. In a unit normal coordinate with modulus \(\eta\) we
have \(|X_j|=\eta\) for every factor on \(H\). On a compact set
the density is bounded by a constant times \(\eta^{2p_H}\).
After division by \(\eta^2\) the normal integral, apart from the
angular factor, is bounded by a constant times
\begin{equation}\label{eq:tube}
 \int_0^{2\epsilon}\eta^{2p_H-1}\dd\eta
       =\frac{(2\epsilon)^{2p_H}}{2p_H}.
\end{equation}
At intersections this bound still holds since the other positive
powers are bounded above there. On the whole space one may bound
them by a polynomial in \(\norm z\) and integrate against the
Gaussian in the normal and tangential coordinates separately.
Consequently \(E|X_j|^{-2}<\infty\), even with any fixed polynomial
growth factor inserted. For two denominators use
\[
 \frac{2}{|X_iX_j|}\le |X_i|^{-2}+|X_j|^{-2}.
\]
In particular no independence of the normals is needed.

Write \(D_j=\partial_{\bar z_j}\), \(D=(D_1,\ldots,D_d)\) for the
complex gradient, distinguishing the coordinate operators from
the numbers \(D_i(s)\) in \eqref{eq:deficits}. We use Wirtinger
derivatives, so \(\partial_{z_j}z_j=1\) and
\(\partial_{\bar z_j}z_j=0\). Inner products in \(L^2(\mu)\) are
conjugate linear in the first argument. On \(\Omega\),
\begin{equation}\label{eq:operators}
 F=DY=\sum_i\alpha_i v_i A_i,\quad A_i=\frac{1}{\overline{X_i}},\quad
 D_j^*=-\partial_{z_j}+\bar z_j-\sum_i s_i\frac{\partial_{z_j}X_i}{X_i}.
\end{equation}
Here \(F\in L^2(\mu;\C^d)\) by \eqref{eq:tube}. The adjoint formula
holds on \(C_c^\infty(\Omega)\) by ordinary integration by parts.
The last coefficient is holomorphic on \(\Omega\), whence
\([D_i,D_j^*]=\delta_{ij}\) on this domain.

Complete the scalar tests in the inner product
\[
 [V,W]=\ip{V}{W}+\ip{DV}{DW}
\]
and denote the completion by \(\V\). The gradient on these tests
is closable. Indeed, if \(V_n\to0\) in \(L^2\) and \(DV_n\to H\)
in vector \(L^2\), then for every compactly supported smooth field
\(W\) on \(\Omega\),
\[
 \ip{H}{W}=\lim_n\ip{V_n}{\textstyle\sum_j D_j^*W_j}=0 .
\]
Such fields are dense by exhaustion of \(\Omega\) and local
smoothing, since the density is smooth and positive there and
the complement is null. Thus \(H=0\). This identifies \(\V\) with
a subspace of \(L^2\) with the indicated distributional derivatives
on \(\Omega\).

For \(g\in L^2(\mu)\), the Riesz representation theorem gives a unique
\(Sg\in\V\) satisfying
\begin{equation}\label{eq:riesz}
 [V,Sg]=\ip{V}{g}\qquad(V\in\V).
\end{equation}
The map \(S\) is linear. Also
\(\ip{Sh}{g}=[Sh,Sg]=\ip{h}{Sg}\) and
\(\norm{Sg}_2^2\le [Sg,Sg]\le\norm{Sg}_2\norm{g}_2\).
Thus \(S\) is a positive self-adjoint contraction on \(L^2\).
We use the same letter for its componentwise action.

\begin{lemma}[Variance test]\label{lem:variance}
With \(I_i=\alpha_i^{-1}\re\ip{F}{v_i SA_i}\) one has
\begin{equation}\label{eq:variance}
 \Var_\mu Y\ \ge\ \ip{F}{SF}=\sum_{i=1}^m\alpha_i^2 I_i .
\end{equation}
\end{lemma}

\begin{proof}
For a test field \(W\) put \(TW=\sum_jD_j^*W_j\). Local adjunction
against the constant one gives \(ETW=0\). Moving one adjoint at a
time and using the commutator gives
\begin{align*}
 \norm{TW}_2^2
 &=\sum_{i,j}\ip{W_i}{D_iD_j^*W_j}\\
 &=\sum_i\norm{W_i}_2^2+\sum_{i,j}\ip{W_i}{D_j^*D_i W_j}
 =\sum_i\norm{W_i}_2^2+\sum_{i,j}\ip{D_jW_i}{D_iW_j}.
\end{align*}
The double sum is real by interchange of the indices. Subtracting
it from the squared norm of the full array gives the exact identity
\begin{equation}\label{eq:curl}
 \sum_j[W_j,W_j]-\norm{TW}_2^2
   =\frac12\sum_{i,j}\norm{D_jW_i-D_iW_j}_2^2 .
\end{equation}
As \(W\) is supported away from the zeros, we may pair \(TW\)
with \(Y\) by local adjunction. Expanding
\(\norm{Y-EY-TW}_2^2\ge0\) yields
\[
 \Var_\mu Y\ge 2\re\ip{F}{W}-\sum_j[W_j,W_j].
\]
The right side is continuous in \(\V^d\). Approximate \(SF\)
there by test fields and use \eqref{eq:riesz}. Finally,
\eqref{eq:operators} and linearity give the sum in
\eqref{eq:variance}.
\end{proof}

\subsection{Two radial integrations by parts}

Fix \(i\). Choose unitary coordinates with first axis \(v_i\).
The scalar form \([\,\cdot\,,\,\cdot\,]\) is invariant under this
change with the measure transported, since the gradient transforms
unitarily. From now on \(s\) denotes the exponent of this one factor,
not the parameter \(t\) of the ray. Write
\begin{equation}\label{eq:one}
 s=s_i,\quad X=X_i,\quad u=|X|^2,\quad A=A_i,\quad
 r=X\sum_{j\ne i}s_j\frac{\partial_X X_j}{X_j},\quad
 t\,v_i^*F=(s+\bar r)A .
\end{equation}
For \(j\ne i\), write \(X_j=c_jX+Y_j\) with \(c_j=v_j^*v_i\) and \(Y_j\)
a linear form in the remaining coordinates. Thus
\(r/X=\sum_{j\ne i}s_j c_j/X_j\), which explains the conjugate in
the last formula. The preceding integrability estimates imply
\begin{equation}\label{eq:integrable}
 E\left[(1+\norm Z)^p\frac{1+|r|^2}{u}\right]<\infty
 \quad\text{for every }p\ge0 .
\end{equation}

\begin{lemma}\label{lem:radial}
For real, continuous, piecewise \(C^1\) functions \(\phi(u)\)
that are locally Lipschitz on \((0,\infty)\), suppose
\(|\phi|+|u\phi'|=O(1/u)\) at zero and has at most polynomial
growth at infinity. With
\(\mathcal A_s\phi=(u-s-1)\phi-u\phi'\),
\begin{equation}\label{eq:radial}
 E[(\re r)\phi]=E[\mathcal A_s\phi],\qquad
 E[|r|^2\phi]=E[(\re r)\mathcal A_s\phi].
\end{equation}
\end{lemma}

\begin{proof}
If \(p_\mu\) is the density, then
\(\bar X\partial_{\bar X}\log p_\mu=s+\bar r-u\).
For \(B=1,r\) use \(\partial_{\bar X} B=0\) on \(\Omega\)
and integrate \(\partial_{\bar X}(\bar X B\phi p_\mu)\) with
cutoffs. The terms away from the cutoffs give
\(E[B\bar r\phi]=E[B\mathcal A_s\phi]\) in the limit.
Real parts give \eqref{eq:radial}.

For the limit, take the product of a smooth cutoff supported on
\(\norm z\le2R\), equal to one on \(\norm z\le R\), and cutoffs
\(\chi(|X_j|/\epsilon)\), with \(0\le\chi\le1\) smooth, zero on
\([0,1]\), and one on \([2,\infty)\). A derivative
\(\bar X\partial_{\bar X}\) on the \(j\)-th cutoff costs at most
\(C|X|/|X_j|\) on its transition tube. For either \(B\) the
absolute error integrand relative to \(\mu\) is bounded by
\[
 C(1+\norm z)^p\frac{1+|r|}{\sqrt u\,|X_j|}.
\]
This is integrable by \eqref{eq:integrable}, \eqref{eq:tube} and
Cauchy--Schwarz. The tube indicators tend to zero almost everywhere.
The outer derivative costs \(O(|X|/R)\) on its annulus and the
corresponding terms vanish by Gaussian decay. All undifferentiated
terms are dominated by \eqref{eq:integrable} with a polynomial
factor. The stated regularity of \(\phi\) permits weak differentiation
on each compact support, with no boundary measure at a corner.
\end{proof}

\subsection{The sign after circular averaging}

\begin{lemma}\label{lem:sign}
For every nonnegative measurable radial function \(\phi\) with
\(E[|r|\phi]<\infty\),
\begin{equation}\label{eq:sign}
 E[(\re r)\phi]\ge0,\qquad
 E\left[\frac{\re r}{u}\right]=1-sE(1/u).
\end{equation}
For \(\phi>0\) almost everywhere, the first inequality is strict
if and only if \(v_i^*v_j\ne0\) for some \(j\ne i\).
\end{lemma}

\begin{proof}
Fix the other coordinates. On a slice where no factor vanishes
identically, let
\[
 W(X)=\prod_{j\ne i}|X_j|^{2s_j},\qquad
 C_W(u)=\frac1{2\pi}\int_0^{2\pi} W(\sqrt u\,e^{\ii\theta})\dd\theta .
\]
Except at the finitely many radii meeting a zero, the circular
mean of \((\re r)W\) is \(u C_W'(u)\). This follows by
applying \((X\partial_X+\bar X\partial_{\bar X})/2\) to the
integrand. Regularize \(W\) by \(e^{H_\epsilon}\), where
\(H_\epsilon=\sum_{j\ne i}s_j\log(|X_j|^2+\epsilon)\). Then
\begin{equation}\label{eq:laplace}
 \Delta e^{H_\epsilon}=e^{H_\epsilon}
 \left(4\sum_{j\ne i}\frac{s_j\epsilon |c_j|^2}{(|X_j|^2+\epsilon)^2}
            +|\nabla H_\epsilon|^2\right)\ge0 .
\end{equation}
By the divergence theorem the regularized \(u C_W'(u)\) equals
\(1/(4\pi)\) times the integral of this Laplacian over
\(|X|^2<u\). Derivatives on a circle avoiding the zeros converge
uniformly as \(\epsilon\downarrow0\). If any \(c_j\ne0\), the
meromorphic function \(r/X\) has a pole with positive residue at
each zero of a varying factor: coincident residues add. Every disk
then contains a compact subdisk of positive area where the limiting
Laplacian \(4|r/X|^2 W\) is strictly positive. If all \(c_j=0\),
then \(r=0\). Slices with an identically zero factor are null since
that factor is a nonzero form in the other coordinates. Integrate the
circular means against the remaining radial factor \(u^se^{-u}\phi(u)\)
and the Gaussian in the other coordinates. Fubini's theorem applies
by hypothesis. This proves the sign and its strictness. Taking
\(\phi=1/u\) in the first identity of \eqref{eq:radial} proves
the second assertion of \eqref{eq:sign}.
\end{proof}

The use of \(\phi\) in this lemma is important. A lower estimate for
a radial coefficient may be integrated against \(\re r\) even though
the corresponding pointwise comparison after multiplication by
\(\re r\) can fail.

\section{The solution for one independent factor}\label{sec:gamma}

In the model case \(r=0\), the adjoint in the \(X\) coordinate
sends \(X\beta(u)\) to \(\mathcal A_s\beta\). For the variance
test to be exact in this coordinate, the natural choice is
\[
 \mathcal A_s\beta=\log u-\psi(1+s).
\]
Indeed \(\partial_{\bar X}\log u=A\), and commuting the derivative
past the adjoint gives the operator defining \(S\). We need both
the radial derivative of this solution and its variation with the
shape \(1+s\). An integral formula makes it possible to compare
them.

\subsection{An integral solution of the gamma equation}

For \(v,u>0\) define
\begin{align}
 k(v)&=\int_0^\infty\frac{e^{-t}}{t+v}\dd t,\qquad
 H(v)=-vk'(v)=1-vk(v)=\int_0^\infty\frac{t e^{-t}}{t+v}\dd t,
       \label{eq:kernel}\\
 \beta(u)&=\int_0^1(1-y)^s k(uy)\dd y,\qquad
 \ell=-u\beta',\qquad \gamma=-\partial_s\beta .
       \label{eq:beta}
\end{align}
A prime denotes differentiation of a function in its radial
argument. Integration by parts in \(t\) gives \(k'=k-1/v\).
In particular
\begin{equation}\label{eq:H}
 0<H(v)<1,\qquad
 0<-vH'(v)=1-(1+v)H(v)\le H(v),
\end{equation}
where the inequalities follow directly from the last integral
in \eqref{eq:kernel} and its derivative.

Splitting the integral for \(k\) at \(1\) gives
\(k(v)=O(1+|\log v|)\) at zero, and \(k\) is decreasing.
On compact intervals of positive \(u\), this gives a bound
\(C(1+|\log y|)\) for \(k(uy)\). The quantities \(v k'(v)\)
and \(v^2k''(v)=H(v)-vH'(v)\) are bounded. These estimates
justify differentiating \eqref{eq:beta} twice in \(u\), also with
a derivative in \(s\) since the additional factor \(\log(1-y)\)
is integrable against these majorants, locally uniformly in \(s>0\).
More generally, for \(n\ge1\) the integral for \(k\) gives
\(|v^n k^{(n)}(v)|\le (n-1)!\) by dropping \(e^{-t}\).
Thus \(\beta\) is smooth for positive arguments. Both \(\beta,\gamma\)
are at most logarithmic at zero and bounded at infinity, and
\(u\beta',u\gamma'\) are bounded on the whole half-line.

\begin{lemma}\label{lem:gamma}
The functions in \eqref{eq:beta} satisfy
\begin{align}
 (u-s-1)\beta-u\beta'&=\log u-\psi(1+s),\label{eq:gamma}\\
 \beta+(u-s-2)\beta'-u\beta''&=1/u,\qquad
 u\beta=1+(u-s-1)\ell-u\ell',\label{eq:gammaU}\\
 (u-s-1)\gamma-u\gamma'&=\ps-\beta.\label{eq:gammaS}
\end{align}
In the original tilted law, with \(r\) as in \eqref{eq:one},
\begin{equation}\label{eq:Ebeta}
 E\beta=\ps-E[(\re r)\gamma] .
\end{equation}
\end{lemma}

\begin{proof}
Substitute \(k'=k-1/v\) into the left side of \eqref{eq:gamma}.
The derivative of the resulting integrand satisfies
\begin{align*}
 &\partial_u\big\{(1-y)^s[(u(1-y)-s-1)k(uy)+1]\big\}\\
 &\hspace{30mm}
   =\partial_y\big\{(1-y)^{s+1}y k'(uy)\big\},
\end{align*}
by \((v k'(v))'=k(v)+v k'(v)\).
The two boundary values on the right are \(-1/u\) at \(y=0\)
and zero at \(y=1\). Integration over \(y\) gives \(1/u\), as
required. To fix the integration constant, use
\[
 u^s e^{-u}\mathcal A_s\beta
   =-\frac{\mathrm d}{\mathrm du}\big(u^{s+1}e^{-u}\beta\big).
\]
The boundary terms vanish at both ends by the preceding bounds.
The gamma mean of \(\log u\) is \(\psi(1+s)\) by differentiation
of the gamma integral. This proves \eqref{eq:gamma}.
Differentiating in \(u\) and in \(s\) gives
\eqref{eq:gammaU} and \eqref{eq:gammaS}. Apply
Lemma~\ref{lem:radial} to \(\gamma\) for \eqref{eq:Ebeta}.
\end{proof}

\subsection{Bounds on the radial derivatives}

Put \(\rho=s/(s+1)\), \(\tau=(s+2)/(s+1)\) and write
\begin{equation}\label{eq:abc}
 a=s\ell,\qquad b=-ua',\qquad
 c=\rho-a-b=su\int_0^1 y(1-y)^sH(uy)\dd y .
\end{equation}
The last equality follows from \eqref{eq:H} and
\(a=s\int_0^1(1-y)^s H(uy)\dd y\).
In particular \(a\) is strictly decreasing and \(c>0\).

\begin{lemma}\label{lem:abc}
For all \(s,u>0\),
\begin{align}
 0<a<\rho,\qquad 0<b&\le a(1-a/\rho),\qquad
      a>1/2\ \Longrightarrow\ u<s,\label{eq:ab}\\
 b^2&\le \tfrac27 ac,\label{eq:b2}\\
 \frac{\rho u}{(s+2)(2+2u/(s+3))}&\le c\le\frac{ua}{s+2}.
       \label{eq:c}
\end{align}
\end{lemma}

\begin{proof}
Let \(T\) and \(Y_0\) be independent with respective densities
\(e^{-t}\) on \((0,\infty)\) and \((s+1)(1-y)^s\) on \((0,1)\).
For \(V=T/(T+uY_0)\), we have
\[
 a=\rho\,\E V,\qquad b=\rho\,\E[V(1-V)] .
\]
The variance of \(V\) gives \(b\le a-a^2/\rho\). If \(u\ge s\),
monotonicity of \(H\), the bound \((1-y)^s\le e^{-sy}\) and
\(x=sy\) give
\[
 a\le\int_0^\infty e^{-x}H(x)\dd x
   =\int_0^\infty\int_0^\infty\frac{t}{t+x}e^{-t-x}\dd t\dd x
   =\tfrac12
\]
by symmetry. This proves \eqref{eq:ab}.

The estimate \eqref{eq:b2} needs more information at small \(u\)
than \(b<a\) provides. To control the logarithmic derivative of
\(H\), set \(\lambda=\sqrt{2/7}\) and
\(h(v)=(1+v+\lambda\sqrt v)^{-1}\). Direct calculation gives
\[
 vh'-(1+v)h+1
  =\sqrt v\,h^2\big\{\lambda/2+(\lambda^2-1)\sqrt v+\lambda v\big\}>0.
\]
Indeed the quadratic in \(\sqrt v\) has positive leading coefficient
and discriminant \((1-\lambda^2)^2-2\lambda^2=-3/49\).
For \(H\) the left side is zero by \eqref{eq:H}. Subtracting
shows that \(e^{-v}(H-h)/v\) is decreasing. It tends to zero
at infinity, so \(H\ge h\). Equivalently,
\[
 -vH'(v)\le\lambda\sqrt v\,H(v).
\]
For the positive measure \(\dd\nu=s(1-y)^sH(uy)\dd y\) on \((0,1)\)
this implies
\[
 b^2\le\lambda^2\left(\int\sqrt{uy}\dd\nu\right)^2
       \le\lambda^2\int\dd\nu\int uy\dd\nu=\tfrac27 ac .
\]

For \eqref{eq:c} note that
\(c=\rho u\,\E[Y_0 H(uY_0)]\).
The covariance of \(Y_0\) and \(H(uY_0)\) is nonpositive, by
averaging the product of differences at two independent copies.
Since \(\E Y_0=1/(s+2)\), this gives the upper estimate.
Cauchy--Schwarz gives
\[
 1=(\E T)^2\le H(v)\E[T(T+v)]=(2+v)H(v).
\]
Applying it once more and using
\(\E Y_0^2=2/((s+2)(s+3))\) gives
\[
 \E\frac{Y_0}{2+uY_0}
 \ge\frac{(\E Y_0)^2}{2\E Y_0+u\E Y_0^2}
 =\frac{1}{(s+2)(2+2u/(s+3))}.
\]
These two estimates yield the lower bound on \(c\).
\end{proof}

\subsection{Variation with the gamma shape}

The term \(\gamma\) in \eqref{eq:Ebeta} must be combined with the
radial derivative before the error from the other factors is
estimated. The following inequality gives the required comparison.

\begin{lemma}\label{lem:B}
If \(B=\beta-\ell-s\gamma\), then
\begin{equation}\label{eq:B}
 su B\ \ge\ (\rho-a+b)/2 .
\end{equation}
\end{lemma}

\begin{proof}
Since \(\partial_y(yk(uy))=k(uy)-H(uy)\), integration by parts in
\(\beta-\ell\) followed by the formula for \(\gamma\) gives
\[
 B=s\int_0^1(1-y)^{s-1}
       \{y+(1-y)\log(1-y)\}\,k(uy)\dd y .
\]
Here \(yk(uy)\to0\) at zero, and the weight \((1-y)^s\) vanishes
at one. Its derivative is integrable there for all \(s>0\).
The expression in braces vanishes at zero and has derivative
\(-\log(1-y)\ge y\), so it is at least \(y^2/2\).
A second integration by parts, this time with \(y^2k(uy)\), yields
\[
 suB\ge\frac{su}{2}
      \int_0^1 (1-y)^s y\{2k(uy)-H(uy)\}\dd y .
\]
By \eqref{eq:kernel}, \(su\int_0^1 (1-y)^s y k(uy)\dd y=\rho-a\).
By \eqref{eq:abc}, the analogous integral with \(H\) equals
\(\rho-a-b\). This gives \eqref{eq:B}.
\end{proof}

\section{The residual equation and its derivative energy}\label{sec:energy}

Return to the \(i\)-th term of \eqref{eq:variance}. We keep the
notation of \eqref{eq:one} and put
\[
 U_0=X\beta(u),\qquad G=\ell r A,\qquad w=SG .
\]
Here \(G,\bar r A\in L^2(\mu)\) by \eqref{eq:integrable}
and \(\ell\le1/(s+1)\). In solving for \(SA\), the perturbation
\(G\) contains \(r\), whereas \(v_i^*F\) contains \(\bar r\).
Keeping these two terms distinct will allow us to use an estimate
independent of the argument of \(r\).

\subsection{The exact identity}

\begin{lemma}\label{lem:residual}
We have
\begin{equation}\label{eq:residual}
 SA=U_0-w
\end{equation}
and the contribution \(I_i\) in Lemma~\ref{lem:variance} satisfies
\begin{equation}\label{eq:energy}
 s I_i=sE\beta+E[(\re r)\beta(1-a)]
       -\big(\re\ip{\bar r A}{w}-s[w,w]\big).
\end{equation}
\end{lemma}

\begin{proof}
Only the first component of \(DU_0\) can be nonzero. It is
\(X^2\beta'\), whose \(X\)-derivative is \(2X\beta'+Xu\beta''\).
Since the logarithmic term in the adjoint is \(-(s+r)/X\),
\eqref{eq:gammaU} gives on \(\Omega\)
\begin{equation}\label{eq:weakop}
 \Big(1+\sum_jD_j^*D_j\Big)U_0
   = X\big\{\beta+(u-s-2-r)\beta'-u\beta''\big\}
   = A+G .
\end{equation}
This proves \([V,U_0]=\ip{V}{A+G}\) on compactly supported tests.

We check \(U_0\in\V\) before extending this identity. Its modulus
is \(O(\sqrt u(1+|\log u|))\) at zero and has polynomial growth
at infinity, while \(\norm{DU_0}=\ell\) is bounded. Multiply by
the product cutoffs of Lemma~\ref{lem:radial}. Terms with a
derivative on the \(j\)-th inner cutoff are bounded in square by
\(C|U_0|^2/|X_j|^2\) on that tube. This is integrable, and its
integral on bounded subsets of the tube is
\(O(\epsilon^{2p_{H_j}})\) by \eqref{eq:tube}, with
\(H_j=\ker X_j\). Derivatives of the outer cutoff are bounded by
\(C/R\). Dominated convergence for the functions and gradients
proves convergence in the form norm. Now the weak identity extends
to \(\V\) by continuity, giving \(U_0=S(A+G)\).

Since \(s/\alpha_i=t\), equations \eqref{eq:one} and \eqref{eq:residual} give
\[
 sI_i=\re\ip{(s+\bar r)A}{U_0-w}=sE\beta+E[(\re r)\beta]
           -s\re\ip{A}{w}-\re\ip{\bar r A}{w}.
\]
The third term can be evaluated using self-adjointness and the
weak equation for \(w\),
\[
 \ip{A}{w}=\ip{SA}{G}=\ip{U_0-w}{G}
                =E[\beta\ell r]-[w,w].
\]
Since \(a=s\ell\), substitution gives \eqref{eq:energy}.
\end{proof}

\subsection{Choosing a radial multiplier}

Bounding \([w,w]\) below by \(\norm w_2^2\) and completing a
square would cost \(E[|r|^2/(4su)]\). We need a smaller cost
when \(a\) is small. A test of the equation for \(w\) against
\(qw\) changes the coefficient \(s\) of the energy to \(s+q\),
at the expense of replacing the source \(\bar r A\) by
\(\bar r A+qG\). If we first leave out the derivative of a
nonnegative radial \(q\), the coefficient to minimize is
\((1+q\ell)^2/(s+q)\). Its derivative in \(q\) is
\[
 \frac{(1+q\ell)(2a-1+q\ell)}{(s+q)^2}.
\]
The minimizer is therefore \(q=s(1/a-2)_+\), where
\(x_+=\max\{x,0\}\). We now account for its derivative.

Set
\begin{equation}\label{eq:cost}
 \eta(u)=\frac{\rho}{12\max\{u,\tau\}},\qquad
 e(u)=a(1-a)+(a-1/2)_+^2+\eta(u) .
\end{equation}
The correction \(\eta\) is bounded at zero and decays like \(1/u\)
at infinity. Both properties will be used in the radial integration.

\begin{proposition}\label{prop:cost}
For the residual defined above,
\begin{equation}\label{eq:costbound}
 \re\ip{\bar r A}{w}-s[w,w]\ \le\
       E\left[\frac{|r|^2}{su}\,e(u)\right].
\end{equation}
\end{proposition}

\begin{proof}
Put \(T_0=s+q\) and let \(\zeta\) denote the relative loss that
will arise from completing the square in \(\norm{Dw}\). Explicitly,
\begin{equation}\label{eq:zeta}
 \zeta=\frac{u(T_0')^2}{4T_0^2}
   =\begin{cases}
     \displaystyle\frac{b^2}{4ua^2(1-a)^2},&a<1/2,\\[4pt]
     0,&a>1/2 .
   \end{cases}
\end{equation}
Indeed, on \(a<1/2\), \(T_0=s(1-a)/a\) and \(uT_0'=sb/a^2\).
Because \(a\) is strictly decreasing, the corner can occur at
only one radius, a null set. By \eqref{eq:b2} and \eqref{eq:c},
\begin{equation}\label{eq:loss}
 \zeta\le\frac{2/7}{4(s+2)(1-a)^2}\le\frac2{21}<\frac1{10}
       \quad (a<1/2).
\end{equation}
For \(s\ge1\), \((s+2)(1-a)^2\ge3/4\) on this branch. For \(s\le1\)
use \(a\le\rho\) and \(4(s+2)-3(s+1)^2=(1-s)(3s+5)\ge0\).

To justify the test, truncate \(q_n=\min(q,n)\) and write
\(T_n=s+q_n\), \(\zeta_n=u(T_n')^2/(4T_n^2)\). Truncation can
only decrease \(\zeta\), since the derivative vanishes on the
truncated portion. Thus
\[
 \norm{DT_n}=\sqrt u\,|T_n'|\le 2(s+n)/\sqrt{10}.
\]
Also \(a\to\rho\) as \(u\downarrow0\) by dominated convergence
in \eqref{eq:kernel}, so \(q\to(1-s)_+\). As a function of
\(|X|\), \(T_n\) is continuous and piecewise smooth with derivative
bounded by twice the displayed bound. It extends as a Lipschitz
function of the complex coordinate. Multiplication by \(q_n\)
preserves \(\V\). Indeed for a compactly supported smooth input
one may smooth the product locally in \(\Omega\), where the
density is bounded above and below on a compact neighborhood of
the support. The product rule and the bounds for \(q_n,Dq_n\)
then give continuity on the completion.

Taking \(V=q_nw\) in \eqref{eq:riesz} for \(w=SG\) yields
\[
 \re\ip{\bar r A}{w}-s[w,w]
     =\re\ip{\bar r A+q_n G}{w}-\re[T_n w,w].
\]
The first square completion gives
\begin{align*}
 \re[T_n w,w]
 &\ge E\big[T_n|w|^2+T_n\norm{Dw}^2
          -\sqrt u\,|T_n'|\,|w|\norm{Dw}\big]\\
 &\ge E[T_n(1-\zeta_n)|w|^2] .
\end{align*}
This uses the full derivative energy, including the region where
\(q_n=0\). Since \(|\bar r A+q_nG|\le(1+q_n\ell)|r|/\sqrt u\),
a second square completion, in \(|w|\), gives
\begin{equation}\label{eq:complete}
 \re\ip{\bar r A}{w}-s[w,w]\le
 E\left[\frac{|r|^2}{u}\frac{(1+q_n\ell)^2}{4T_n(1-\zeta_n)}\right].
\end{equation}
Now \(0\le q_n\ell\le(1-2a)_+\le1\) and \(T_n\ge s\), so the
second fraction is at most \(10/(9s)\). By \eqref{eq:integrable}
we can pass to the limit almost everywhere and in the integral.
Only the right side of \eqref{eq:complete} needs a limit. In
particular we need no domain assertion for the unbounded product
\(qw\).

It remains to bound the limiting fraction multiplied by \(s\).
For \(a>1/2\) it is \(1/4=a(1-a)+(a-1/2)^2\).
For \(a<1/2\) it is \(a(1-a)/(1-\zeta)\), whose excess over
\(a(1-a)\) is
\begin{equation}\label{eq:excess}
 \frac{b^2}{4ua(1-a)(1-\zeta)} .
\end{equation}
First, \(b^2\le(2/7)ua^2/(s+2)\) by Lemma~\ref{lem:abc} and
\(a/(1-a)\le s\). Hence \eqref{eq:excess} is at most
\[
 \frac{(2/7)s}{4(s+2)(9/10)}
 \le\frac{s}{12(s+2)}=\frac{\rho}{12\tau}.
\]
Second, with \(x=a/\rho\), \eqref{eq:ab} gives
\[
 \frac{b^2}{a(1-a)}
   \le\rho\,\frac{x(1-x)^2}{1-\rho x}
   \le\rho x(1-x)\le\rho/4 .
\]
Consequently \eqref{eq:excess} is at most
\(\rho/(16u(9/10))\le\rho/(12u)\). The smaller of the two bounds
is \(\eta(u)\). This proves \eqref{eq:costbound}.
\end{proof}

\section{The radial margin and the curvature theorem}\label{sec:margin}

It remains to compare \(I_i\) with a single trigamma term.
Substitute \eqref{eq:costbound} into \eqref{eq:energy} and use
\eqref{eq:Ebeta}. To replace the quadratic term in \(r\) by a
linear one, take \(\phi=e/(su)\) in the second identity of
\eqref{eq:radial}. The function \(e\) is continuous and piecewise
smooth, and \(e,ue'\) are bounded by \eqref{eq:ab} and
\eqref{eq:cost}. In particular the hypotheses of that lemma hold.
Since
\[
 \mathcal A_s\left(\frac{e}{su}\right)
     =\left(1-\frac{s}{u}\right)\frac{e}{s}-\frac{e'}{s},
\]
we obtain
\begin{align}
 s I_i&\ge s\ps+E[(\re r)J(u)],\label{eq:score}\\
 J(u)&=\beta(1-a)-s\gamma-\left(1-\frac{s}{u}\right)\frac{e}{s}
                 +\frac{e'}s .\label{eq:J}
\end{align}
All the information about the other factors in the last expectation
enters through \(r\) and the density. The coefficient \(J\) depends
only on \(s,u\).

\subsection{Cancellation of the gamma terms}

First keep only \(e_0=a(1-a)\) in place of \(e\) in \eqref{eq:J},
and write \(J_0\) for the result. Using \(a=s\ell\) and
\eqref{eq:gammaU} gives
\[
 J_0=\frac{(1-a)(1-\ell)}u-a\ell'-s\gamma .
\]
The identities \(s\gamma=\beta-\ell-B\) and
\(su\beta=s+(u-s-1)a+b\) now cancel the terms linear in \(\beta\),
giving
\begin{align}
 suJ_0&=a^2-(1-a)b+suB\notag\\
      &\ge a^2-(1-a)b+\tfrac12(\rho-a+b)
       =\tfrac{\rho}{2}+(a-\tfrac12)(a+b).\label{eq:J0}
\end{align}
Here the inequality is Lemma~\ref{lem:B}. Restoring the other
terms of \eqref{eq:cost} adds exactly
\begin{equation}\label{eq:hinge}
 su(J-J_0)=(s-u)(a-1/2)_+^2-2b(a-1/2)_++\Delta_s(u)
\end{equation}
where, away from \(u=\tau\),
\begin{equation}\label{eq:Delta}
 \Delta_s(u)=(s-u)\eta(u)+u\eta'(u)=
 \begin{cases}
    \rho(s-u)/(12\tau),&u<\tau,\\
    -\rho\big(1+(1-s)/u\big)/12,&u>\tau .
 \end{cases}
\end{equation}
The value at the corner is immaterial since \(u\) has a density.

\begin{lemma}[Uniform radial margin]\label{lem:margin}
For each \(s>0\), \(suJ(u)> s^2\kappa(s)\) for almost all \(u>0\),
with \(\kappa\) as in \eqref{eq:coefficient}.
\end{lemma}

\begin{proof}
\emph{The range \(s\ge1\).}
Both branches in \eqref{eq:Delta} give
\(\Delta_s\ge-\rho/12\). When \(a\le1/2\), use \(b\le a\) to get
\[
 (a-1/2)(a+b)\ge 2a^2-a=2(a-1/4)^2-1/8.
\]
When \(a>1/2\), Lemma~\ref{lem:abc} gives \(u<s\), so
the term \((s-u)(a-1/2)^2\) is nonnegative. Combining the
remaining term in \(b\) with \eqref{eq:J0} leaves
\((a-1/2)(a-b)\ge0\) in addition to \(\rho/2\).
The bound by \(-1/8\) is strict, since equality would require
\(a=1/4\) and \(b=a\), contrary to \eqref{eq:ab}. Hence
\begin{equation}\label{eq:twelve}
 suJ>\frac{5\rho}{12}-\frac18\ge
 \frac{\rho^2}{4(1-\rho+\rho^2)}=s^2\kappa(s).
\end{equation}
After multiplication by \(24(1-\rho+\rho^2)\), the difference in
the weak inequality is \((2\rho-1)(5\rho^2-7\rho+3)\ge0\).

\emph{The range \(0<s<1\).}
Now \(a<\rho<1/2\). The loss of \(1/8\) in the preceding
argument would be too large. Instead, the last expression in
\eqref{eq:J0} equals
\[
 a(a+b)+\frac{\rho-a-b}{2}=a(a+b)+\frac c2.
\]
The two terms compensate for each other. Indeed,
\(b\le a(1-a/\rho)\) implies \(c\ge\rho(1-a/\rho)^2\). Thus, with
\(x=\sqrt{c/\rho}\in(0,1)\), we have \(a\ge\rho(1-x)\) and
\(a+b=\rho(1-x^2)\). It follows that
\[
 a(a+b)+c/2\ge \rho^2(1-x+x^3)+(1/2-\rho)c
 >\tfrac7{12}\rho^2+(1/2-\rho)c,
\]
since \(x-x^3\le 2/(3\sqrt3)<5/12\). Using \eqref{eq:c} now gives
\begin{equation}\label{eq:envelope}
 \frac{suJ}{\rho}>\frac{\rho}3+F_s(u),\qquad
 F_s(u)=\frac{\rho}4+
 \Big(\frac12-\rho\Big)\frac{s+3}{2(s+2)}\frac{u}{u+s+3}
 +\frac{\Delta_s(u)}{\rho}.
\end{equation}
By \eqref{eq:Delta}, \(F_s\) is concave on \((0,\tau)\), jumps down
at \(\tau\) and increases on \((\tau,\infty)\). It suffices to check
two limits. We have \(F_s(0+)=\rho/4+s/(12\tau)>0\), and
\[
 F_s(\tau+)=\frac{s^5+8s^4+19s^3+10s^2-8s+3}
 {12(s+1)(s+2)(s^2+5s+5)}>0
\]
since \(10s^2-8s+3>0\). Thus \(suJ>\rho^2/3\ge s^2\kappa(s)\);
the last comparison is \(4(1+s+s^2)-3(1+s)^2=(1-s)^2\ge0\).
\end{proof}

\begin{proof}[Proof of Theorems~\ref{th:curv} and~\ref{th:ray}]
Apply Lemma~\ref{lem:sign} to the nonnegative radial coefficient
\(J(u)-s\kappa(s)/u\), redefining it at exceptional radii if
necessary. Its product with \(|r|\) is integrable by
\eqref{eq:integrable}, \eqref{eq:beta} and the bounds for \(e,ue'\).
Equations \eqref{eq:score} and \eqref{eq:sign} give
\begin{equation}\label{eq:factor}
 I_i\ge\psi'(1+s_i)+\kappa(s_i)\bigl(1-s_iE|X_i|^{-2}\bigr).
\end{equation}
The radial difference is positive almost everywhere by
Lemma~\ref{lem:margin}. Thus \eqref{eq:factor} is strict and its
deficit is positive whenever the factor has a nonorthogonal partner;
otherwise the deficit vanishes. Multiply by \(\alpha_i^2\), sum in
\eqref{eq:variance} and use \eqref{eq:rayvar}. This proves
\eqref{eq:ray}, hence also \eqref{eq:high}. For orthogonal vectors
independence gives \(L_\alpha(t)=t\sum_i\alpha_i\log\norm{v_i}^2\).

Finally \(e^{tY}\le1+e^Y\) for \(0<t\le1\) on the full-measure set
\(\Omega\). Dominated convergence gives \(L_\alpha(t)\to0\) at zero.
Passing to the limit in the convexity inequality at a positive
left endpoint extends it to \([0,\infty)\).
\end{proof}

\section{Permanents, the sphere and positive rays}\label{sec:consequences}

\subsection{Gaussian matching}

We use the untilted Gaussian inner product on holomorphic polynomials,
with the first slot conjugate linear. For a multi-index
\(\nu\in\mathbb Z_{\ge0}^d\), write
\(z^\nu=\prod_j z_j^{\nu_j}\), \(\nu!=\prod_j\nu_j!\) and
\(|\nu|=\sum_j\nu_j\). Coordinate polar integration gives
\begin{equation}\label{eq:monomial}
 \ip{z^\nu}{z^\omega}=\one_{\{\nu=\omega\}}\,\nu! .
\end{equation}
Consequently the inner product of two products of \(n\) linear
forms is the permanent of their matrix of pairings. To see this,
expand each product in coordinates. Only terms with equal
multiplicities in every coordinate survive. The product of
factorials counts the bijections matching occurrences of equal
coordinates, and summing over coordinates for a fixed bijection
gives the corresponding product of pairings. For \(f^k\) each
pairing is \(\ip{v_i^*Z}{v_j^*Z}=v_j^*v_i\). Transposition
invariance therefore gives
\begin{equation}\label{eq:matching}
 \norm{f^k}_2^2=\per(J_k\otimes M),\qquad \norm f_2^2=P .
\end{equation}

\subsection{Increasing increments and equality}

\begin{proof}[Proof of Theorem~\ref{th:per}]
If \(M_{ii}=0\), then \(v_i=0\), so \(f=0\) and the repeated
matrices have a zero row. Thus \(P=R(M)=Q_s=0\) for \(s>0\),
and all the stated comparisons follow, including endpoints by
\(Q_0=1\). Henceforth \(M\) has positive diagonal. By
\eqref{eq:matching}, \(Q_1=P>0\).

For each \(y>0\), convexity makes \(L(x+y)-L(x)\)
nondecreasing in \(x\ge0\). It is strictly increasing when
\(M\) is nondiagonal, by comparing derivatives at positive
arguments and using continuity at zero. Comparison at \(x=0\)
gives \(Q_{x+y}\ge Q_xQ_y\). In particular \(Q_{s+1}\ge P Q_s\).
Comparing the unit increments starting at \(k-1\) and \(k\)
gives the midpoint inequality, and comparing those starting at
\(1\) and \(s\ge1\) gives the first part of \eqref{eq:strong}.
The secant inequality from zero to \(t\ge1\) gives
\(L(1)\le L(t)/t\), hence \(Q_t\ge P^t\). For nondiagonal \(M\)
this is strict when \(t>1\), since equality would force
affinity on \([0,t]\). This proves \eqref{eq:ints} and
\eqref{eq:real} with the claimed equality conditions.

To obtain the sphere comparison, let \(\sigma\) be uniform
probability measure on the unit sphere in \(\C^d\).
The Gaussian squared radius has density
\(r^{d-1}e^{-r}/\Gamma(d)\) and is independent of the direction.
Homogeneity gives
\begin{equation}\label{eq:polar}
 Q_k=\frac{\Gamma(d+mk)}{\Gamma(d)(k!)^m}
       \int_{\norm z=1}|f(z)|^{2k}\dd\sigma(z).
\end{equation}
The ratio of successive prefactors is
\(\prod_{j=0}^{m-1}(d+mk+j)/(k+1)^m\to m^m\).
Averaging their logarithmic increments yields the same limit
for their \(k\)-th roots. The \(k\)-th root of the integral
tends to \(\max_{\norm z=1}|f(z)|^2\), since every neighborhood
of a maximizer has positive measure. Thus
\begin{equation}\label{eq:limit}
 \lim_{k\to\infty}Q_k^{1/k}=R(M).
\end{equation}
For any fixed integer \(j\ge1\), monotonicity of the unit
increments gives \(Q_k\ge Q_j(Q_{j+1}/Q_j)^{k-j}\) for \(k>j\).
Using \(j=1,2\) in this bound proves
\[
 R(M)\ge Q_3/Q_2\ge Q_2/P\ge P.
\]
The last two comparisons are strict for nondiagonal \(M\).
In the diagonal case \(Q_s=P^s\) and \eqref{eq:limit} gives
\(R(M)=P\).

For the known lower bound of \eqref{eq:sandwich}, rotate a
maximizing unit direction to the first axis. The single monomial
\(z_1^m\) contributes
\[
 P=\norm f_2^2\ge m!|f(e_1)|^2=\frac{m!}{m^m}R(M).
\]
Equality forces \(f\) to be a multiple of \(z_1^m\) by
\eqref{eq:monomial}. Unique factorization then makes all forms
proportional to \(z_1\), and conversely proportional forms give
equality.
\end{proof}

\subsection{A weighted sphere comparison}

The ray parameter need not come from integral multiplicities. For
\(A=\sum_i\alpha_i\) set
\[
 R_\alpha=\max_{\norm z^2=A}
       \prod_i\left(\frac{|v_i^*z|^2}{\alpha_i}\right)^{\alpha_i},
 \qquad Q_\alpha(t)=\exp L_\alpha(t).
\]
The division by \(\alpha_i\) makes the upper bound exact for
orthogonal forms, regardless of their relative weights.

\begin{corollary}\label{cor:weighted}
For nonzero forms and positive weights,
\begin{equation}\label{eq:weighted}
 \frac{\Gamma(1+A)}{A^A}\prod_i\frac{\alpha_i^{\alpha_i}}{\Gamma(1+\alpha_i)}
       R_\alpha\ \le\ Q_\alpha(1)\ \le\ R_\alpha .
\end{equation}
Equality on the left holds exactly in rank one, and on the right
exactly for orthogonal forms. More generally, for \(0\le a<b\),
\(Q_\alpha(b)/Q_\alpha(a)\le R_\alpha^{b-a}\), with the same upper
equality criterion.
\end{corollary}

\begin{proof}
Put \(W(z)=\prod_i|v_i^*z|^{2\alpha_i}\). As in \eqref{eq:polar},
\[
 Q_\alpha(t)=\frac{\Gamma(d+tA)}{\Gamma(d)\prod_i\Gamma(1+t\alpha_i)}
                \int_{\norm z=1} W(z)^t\dd\sigma(z).
\]
By Stirling's formula the prefactor to the power \(1/t\) tends to
\(A^A/\prod_i\alpha_i^{\alpha_i}\), so \(L_\alpha(t)/t\to\log R_\alpha\).
A secant slope of a convex function cannot exceed this limit;
strict convexity makes the comparison strict. For orthogonal forms
weighted arithmetic--geometric mean gives \(R_\alpha=\prod_i\norm{v_i}^{2\alpha_i}\).

For the other direction let \(e\) be a maximizing unit vector for
\(W\) and write \(Z=\xi e+Z_\perp\) in independent Gaussian coordinates.
For fixed \(\xi\ne0\) and \(Z_\perp\), the function
\(w\mapsto W(\xi e+wZ_\perp)\) is subharmonic by \eqref{eq:laplace}.
Its unit-circle average is at least its central value, strictly so
if some \(v_i^*Z_\perp\ne0\), by the positive-residue argument in
Lemma~\ref{lem:sign}. This event has probability one unless all
forms are parallel to \(e\). Rotational invariance therefore gives
\(\E W(Z)\ge\E|\xi|^{2A}W(e)=\Gamma(1+A)W(e)\), with precisely the
claimed equality case. This is the lower bound in \eqref{eq:weighted}.
\end{proof}

\section{An independent proof of the slope bound by matrix resolvents}\label{sec:resolvent}

We prove Theorem~\ref{th:slope} without using the curvature estimate.
The logarithm of the product is additive in the coordinates. After
diagonal scaling, the spherical maximum can be compared with the
same sum of logarithms minus a single quadratic form of a matrix
logarithm. The vector in that quadratic form is the vector of ones,
so the off-diagonal entries of the resolvent must be retained.

\subsection{A deterministic scaling inequality}

For any positive definite \(m\times m\) matrix \(N\), let
\(\log N\) be its Hermitian logarithm and \(\one\) the column of
\(m\) ones. We first show that
\begin{equation}\label{eq:three}
 \log R(N^{-1})\ \ge\ -\one^*(\log N)\one .
\end{equation}
On \(0\le\re w\le1\) consider the function
\[
 \Phi(w)=\prod_{j=1}^m\big(\exp(-w\log N/2)\one\big)_j .
\]
It is analytic and bounded on the strip by the spectral theorem.
On the left boundary the vector has squared norm \(m\), hence
\(|\Phi|^2\le1\) by the arithmetic-geometric mean inequality. On
the right it is \(N^{-1/2}\) applied to a vector of squared norm
\(m\), so \(|\Phi|^2\le R(N^{-1})\) by the square-root realization
of that Gram matrix. Hadamard's three-lines theorem gives
\[
 |\Phi(t)|^2\le R(N^{-1})^t\qquad(0\le t\le1).
\]
Since \(\Phi(0)=1\), the right derivative of \(\log|\Phi(t)|^2\)
at zero is \(2\re\Phi'(0)=-\one^*(\log N)\one\). This proves
\eqref{eq:three}.

For now assume \(M>0\). Given \(z\in\C^m\) with every \(z_i\ne0\),
let \(D_z=\diag(z_1,\ldots,z_m)\), \(u_i=|z_i|^2\), and take
\begin{equation}\label{eq:N}
 N=D_{\bar z}M^{-1}D_z,\qquad
 N^{-1}=D_z^{-1}M D_{\bar z}^{-1}.
\end{equation}
Dividing the \(i\)-th linear form by \(z_i\) changes the Gram
matrix to \(N^{-1}\) and the maximum to \(R(M)/\prod_i u_i\).
Thus
\begin{equation}\label{eq:deterministic}
 \log R(M)\ \ge\ \sum_i\log u_i-\one^*(\log N)\one .
\end{equation}
This inequality holds for every such scaling. We will choose \(z\)
from the tilted distribution.

\subsection{A one-dimensional stochastic comparison}

Replacing \(v_i\) by \(v_i/\norm{v_i}\) subtracts
\(\sum_i\log M_{ii}\) from both \(L'(s)\) and \(\log R(M)\).
The \(X_i\) and the tilted measure are unchanged. Hence we may
assume \(M_{ii}=1\), so \(z_i=X_i\) under the random choice and
\(u_i=|X_i|^2\). Recall the reference \(U\) and \(E_0\) from
\eqref{eq:gapdef}. We will use
\begin{equation}\label{eq:dominance}
 E_s\varphi(u_i)\le E_0\varphi(U)
\end{equation}
for every bounded decreasing function \(\varphi\). This statement
also holds for singular \(M\).

Indeed, in the original Gaussian space let \(X_i\) be the first
unitary coordinate. With the remaining coordinates fixed, let \(p\)
be the product of the other forms in that variable. The circular
mean of \(|p|^{2s}\) is nondecreasing in the radius. To see this
directly, the smooth functions \((|p|^2+\epsilon)^s\) have
Laplacian
\(4s(|p|^2+\epsilon)^{s-2}(\epsilon+s|p|^2)|p'|^2\ge0\).
Apply the divergence theorem on disks, then let \(\epsilon\downarrow0\)
on each circle. Averaging also over the other Gaussian coordinates
gives a nonnegative nondecreasing function \(w_i(u)\). It is finite
with at most polynomial growth by the product formula. Under the
tilt the law of \(u_i\) is
\[
 \frac{w_i(u)}{E_0 w_i(U)}\,\frac{u^s e^{-u}}{\Gamma(1+s)}\dd u .
\]
If \(U'\) is an independent copy, then
\[
 2\Cov_0(w_i(U),\varphi(U))
  =E_0[(w_i(U)-w_i(U'))(\varphi(U)-\varphi(U'))]\le0 .
\]
This proves \eqref{eq:dominance}.

If \(v_i\) has a nonorthogonal partner, almost every slice has
positive degree in \(X_i\). Each factor independent of \(X_i\)
has nonzero value almost surely in the remaining coordinates.
On every such slice the circular mean tends to infinity by the
leading term of the polynomial. Thus \(w_i\) is nonconstant by
monotone convergence. For strictly decreasing \(\varphi\) the
covariance is then strictly negative. With
\(\varphi(u)=(u+b)^{-2}\), this proves
\begin{equation}\label{eq:gpositive}
 g_M(b)\ge0,\quad
 g_M(b)>0\ \text{for every }b>0\text{ if }M\text{ is nondiagonal}.
\end{equation}

\subsection{The directional resolvent equation}

Continue with \(M>0\) and unit diagonal. At fixed \(s>0\) the tilted
law of \(z=(X_i)_{i=1}^m\) has density proportional to
\begin{equation}\label{eq:outputlaw}
 e^{-z^*M^{-1}z}\prod_i |z_i|^{2s}
\end{equation}
on \(\C^m\). In this subsection \(E=E_s\) refers to this law.
For \(a>0\) set
\begin{align*}
 H&=(N+aI)^{-1},& h&=H\one,& d_i&=H_{ii},& \mathbf d&=(d_i)_{i=1}^m,\\
 K(a)&=E[\one^*h],& K_0(a)&=mE_0(U+a)^{-1},&
 \mathcal D&=E\norm{\mathbf d}^2,& \mathcal D_0&=mE_0(U+a)^{-2}.
\end{align*}
We use calligraphic letters here to distinguish these squared
norms from the inverse-moment deficits. Since
\((N^{-1})_{ii}=1/u_i\), applying scalar Jensen to the spectral
measure of \(N^{-1}\) at \(e_i\) and the concave function
\(x\mapsto x/(1+ax)\) gives the harmonic mean bound
\begin{equation}\label{eq:harmonic}
 0<d_i\le \frac{1/u_i}{1+a/u_i}=\frac1{u_i+a}.
\end{equation}
Indeed \(H=N^{-1}(I+aN^{-1})^{-1}\). Squaring and using
\eqref{eq:dominance} yields
\begin{equation}\label{eq:Dgap}
 \mathcal D_0-\mathcal D\ge g_M(a)\ge0 .
\end{equation}
This controls the diagonal. The next identity brings the
off-diagonal entries into a squared norm.

\begin{lemma}\label{lem:resolvent}
The difference \(B(a)=K(a)-K_0(a)\) satisfies
\begin{equation}\label{eq:ode}
 (s+a)B-\frac a2 B'
   =\frac a2\left(\mathcal D_0-\mathcal D+
                      E\norm{h-\mathbf d}^2\right) .
\end{equation}
In particular
\begin{equation}\label{eq:Bres}
 B(a)\ \ge\ \int_a^\infty e^{-2(b-a)}(a/b)^{2s} g_M(b)\dd b
       \ \ge\ 0 .
\end{equation}
\end{lemma}

\begin{proof}
Use the complex Euler derivative \(R_i=z_i\partial_{z_i}\) and
the coordinate projection \(E_{ii}=e_i e_i^*\). Only the right
diagonal in \eqref{eq:N} is differentiated. Hence
\begin{equation}\label{eq:euler}
 R_iN=NE_{ii},\qquad R_i h=-HNE_{ii}h,\qquad
 R_i h_i=(ad_i-1)h_i,
\end{equation}
using \(HN=I-aH\). Also
\(R_i(z^*M^{-1}z)=(\one^*N)_i\), the \(i\)-th column sum.
Writing \(p_s\) for the normalized density in \eqref{eq:outputlaw},
integrate \(\partial_{z_i}(z_i h_i p_s)\). The derivative of
\(z_i\) supplies the extra one in
\begin{equation}\label{eq:euleribp}
 E[R_i h_i]=E\big[\big((\one^*N)_i-s-1\big)h_i\big].
\end{equation}

For justification, use smooth cutoffs at \(|z_j|=\epsilon\) and
\(\norm z=R\) as in Lemma~\ref{lem:radial}. The Euler derivative
of an inner cutoff vanishes for \(j\ne i\) and is uniformly
bounded on the transition annulus for \(j=i\). The bound
\(\norm h\le\sqrt m/a\) and vanishing annular mass remove this
term. At infinity the positive definite precision gives Gaussian
decay, and all other integrands are bounded by constants times
\(1+\norm z^2\) at fixed \(a\) by \eqref{eq:euler}. Thus both
cutoffs can be removed.

Sum \eqref{eq:euleribp}, substitute \eqref{eq:euler} and use
\(Nh=\one-ah\). Taking real parts gives
\[
 m=(s+a)K+aE[\re(\mathbf d^*h)] .
\]
Differentiation in \(a\) yields \(K'=-E\norm h^2\), since
\(H'=-H^2\) and \(\norm H\le1/a\) imply uniform bounds for both
\(H\) and its derivative on compact positive intervals. Polarization gives
\begin{equation}\label{eq:K}
 m=(s+a)K+\frac a2\big(\mathcal D-K'-E\norm{h-\mathbf d}^2\big).
\end{equation}
For the identity covariance the tilted \(u_i\) are independent
copies of \(U\), \(N=\diag(u_i)\) and \(h=\mathbf d\).
Subtract its equation \eqref{eq:K}, with \(K_0'=-\mathcal D_0\),
from the displayed identity to obtain \eqref{eq:ode}.

The integrating factor gives
\[
 \frac{\mathrm d}{\mathrm da}\{e^{-2a}a^{-2s}B(a)\}
 =-e^{-2a}a^{-2s}
    \left(\mathcal D_0-\mathcal D+E\norm{h-\mathbf d}^2\right).
\]
Since \(0\le K,K_0\le m/a\), the product on the left tends to
zero at infinity. Integration from \(a\) to infinity and
\eqref{eq:Dgap} give \eqref{eq:Bres}.
\end{proof}

\subsection{From the resolvent to the logarithm}

For \(x>0\),
\[
 \log x=\int_0^\infty\left(\frac1{1+a}-\frac1{x+a}\right)\dd a .
\]
At fixed \(x\) the integrand has constant sign. Every integral
over a truncated interval is therefore bounded in modulus by
\(|\log x|\). The Rayleigh quotient of \eqref{eq:N} bounds each
eigenvalue of \(N\) between
\[
 \lambda_{\min}(M^{-1})\min_i u_i
 \quad\text{and}\quad \lambda_{\max}(M^{-1})\max_i u_i .
\]
Its absolute logarithm is at most \(C_M+\sum_i|\log u_i|\).
This is integrable by \eqref{eq:outputlaw}, using the powers at
zero and Gaussian decay at infinity. The spectral weights for
\(\one\) sum to \(m\). The reference law also has finite absolute
logarithmic moment. Applying Fubini on compact positive intervals
and then dominated convergence to the two logarithms proves
\begin{equation}\label{eq:logdiff}
 m\psi(1+s)-E[\one^*(\log N)\one]
       =\int_0^\infty B(a)\dd a\ge0 .
\end{equation}
Here one can take increasing intervals on the right by
\eqref{eq:Bres}. In particular the improper integral is finite.

For the unit-diagonal normalization, \(L'(s)=E\sum_i\log u_i-m\psi(1+s)\).
Take expectations in \eqref{eq:deterministic} and apply
\eqref{eq:logdiff} and \eqref{eq:Bres}. By Tonelli's theorem we
can keep the entire region \(0<a<b\). Setting \(a=bx\) gives
\begin{align}
 \log R(M)-L'(s)
 &\ge \int_0^\infty B(a)\dd a\notag\\
 &\ge\int_0^\infty b\,g_M(b)\int_0^1 e^{-2b(1-x)}x^{2s}\dd x\dd b\notag\\
 &\ge\int_0^\infty\frac{b\,g_M(b)}{2s+2b+1}\dd b .\label{eq:S8}
\end{align}
Here \(e^{-2b(1-x)}\ge x^{2b}\) by \(\log x\le x-1\). On \(1\le b\le2\),
\(b/(2s+2b+1)\ge1/(2s+3)\), proving \eqref{eq:slope} for \(M>0\).

\subsection{Passage to singular covariance}

Suppose \(M\) is singular with unit diagonal. Regularize by
\(M+\epsilon I\) and restore unit diagonal, setting
\[
 M_\epsilon=(M+\epsilon I)/(1+\epsilon).
\]
On one Gaussian space \(\C^m\) use
\(z^{(\epsilon)}=M_\epsilon^{1/2}Z\), also at \(\epsilon=0\).
By diagonalizing \(M\), the positive square roots converge in
operator norm and are uniformly bounded for \(0\le\epsilon\le1\).
The associated products of forms converge uniformly on the
compact sphere, so \(R(M_\epsilon)\to R(M)>0\). Positivity follows
because every limiting form is nonzero.

Let \(x_\epsilon=\prod_i|z_i^{(\epsilon)}|^2\).
For each fixed \(s>0\), both \(x_\epsilon^s\) and
\(x_\epsilon^s\log x_\epsilon\), with value zero at zero, are
dominated by a polynomial in \(\norm Z\) independent of \(\epsilon\).
This follows from the uniform operator bound and boundedness of
\(x^s|\log x|\) on \(0<x\le1\). Dominated convergence and the
positive limiting moment give convergence of the logarithmic
derivatives. For each fixed \(b>0\) the additional inverse squares
in \(g_{M_\epsilon}(b)\) are bounded by \(b^{-2}\), so these functions
converge pointwise to \(g_M(b)\). By \eqref{eq:gpositive} we can
apply Fatou's lemma to the last integral of \eqref{eq:S8}. This gives
\eqref{eq:slope} without any inverse of the limiting covariance.

Finally \eqref{eq:gpositive} gives a strictly positive gap for
nondiagonal \(M\). Integrate the slope bound from \(a>0\) to \(b\)
and use continuity at zero for \(a=0\). If \(a<b\), the strict
gap on any compact interval inside \((a,b)\) preserves strictness
at the endpoints. For diagonal \(M\), independence and the
arithmetic-geometric mean inequality give
\(Q_s=(\prod_i M_{ii})^s\) and \(R(M)=\prod_i M_{ii}\).
Restoring the lengths proves \eqref{eq:upper} and all of
Theorem~\ref{th:slope}. Taking \(a=0,b=1\) and using the elementary
matching identity \eqref{eq:matching} gives \(P\le R(M)\)
independently of log-convexity.

\section{Negative powers and inversion}\label{sec:negative}

For negative powers there is a way to recover the independent
variances without a differential equation. The relevant variables
are logarithms of Laplace parameters. Each has the reference law up
to a translation when all the others are fixed. The translations
are increasing functions of the conditioning variables.

\subsection{The determinant integral and its domain}

For \(p_i>0\) put \(p(S)=\sum_{i\in S}p_i\) and
\[
 H(y)=\det\Big(I_d+\sum_i e^{y_i}v_iv_i^*\Big)
     =\sum_{S\subseteq\{1,\ldots,m\}}\det M[S]\,e^{\sum_{i\in S}y_i},
\]
where \(M[S]\) is the principal submatrix and the empty minor is one.
The expansion follows by moving the rectangular factors across the
determinant and expanding by columns. Thus the nonzero terms correspond
exactly to independent subsets of the vectors. For \(x>0\),
\(\Gamma(p)x^{-p}=\int_{\mathbb R}\exp(py-xe^y)\dd y\). Tonelli's
theorem followed by Gaussian integration gives
\begin{equation}\label{eq:mellin}
 \E\prod_i |v_i^*Z|^{-2p_i}
 =\frac{Z(p)}{\prod_i\Gamma(p_i)},\qquad
 Z(p)=\int_{\mathbb R^m}\frac{e^{p\cdot y}}{H(y)}\dd y .
\end{equation}
Indeed the added quadratic form changes the Gaussian integral by
the reciprocal determinant, as one sees by diagonalization.

The integral is finite if and only if
\begin{equation}\label{eq:rankdomain}
 p(S)<r(S)\qquad (S\ne\varnothing).
\end{equation}
For integral weights the threshold \(t_*\) is the familiar log canonical
threshold of a hyperplane arrangement; see Musta\c t\u a~\cite{Mustata}
and Teitler~\cite[Theorem~1.4]{Teitler} for multiplicities. Indeed,
adding all forms in a given span does not increase the rank. We give
a direct argument for real weights.

For necessity put \(y_i\in[n,n+1]\) on \(S\) and \(y_i\in[-1,0]\)
elsewhere. The integral over this box is at least a positive constant
times \(e^{n(p(S)-r(S))}\); sum over positive integers \(n\).
Conversely, order the positive coordinates as
\(z_1=y_{i_1}\ge\cdots\ge z_k=y_{i_k}>0\), put \(z_{k+1}=0\),
and let \(S_j=\{i_1,\ldots,i_j\}\). Keep a vector whenever
it increases the rank. The resulting independent set contains exactly
\(r(S_j)\) of the first \(j\) vectors for every \(j\). Its term alone
bounds the integrand above by a constant times
\[
 \exp\left(-\sum_{j=1}^k (r(S_j)-p(S_j))(z_j-z_{j+1})
                 -\sum_{y_i\le0}p_i|y_i|\right).
\]
On each of the finitely many regions this has exponential decay,
locally uniform in \(p\) satisfying \eqref{eq:rankdomain}. The empty
positive list uses just the empty minor. In particular all polynomial
moments in \(y\) exist and differentiation under the integral is valid.

\subsection{Conditional centering}

Write \(B(p)=\Gamma(p)\Gamma(1-p)\) for \(0<p<1\). In the domain
\eqref{eq:rankdomain} each \(p_i<1\), so the logarithm of the
normalized negative moment is
\[
 \mathcal L(p)=\log Z(p)-\sum_i\log B(p_i).
\]
For comparison, the negative Gaussian product inequalities discussed
in~\cite[Section~4]{ERR} compare moments with products of marginal
moments. Here we compare second derivatives after normalization.

\begin{proposition}\label{prop:conditional}
At every positive \(p\) satisfying \eqref{eq:rankdomain}, the second
derivative of \(\mathcal L\) in any direction \(h\ge0\) is nonnegative.
It is strictly positive for \(h_i>0\) for all \(i\) if \(M\) is nondiagonal.
\end{proposition}

\begin{proof}
Give \(y\) the probability density \(e^{p\cdot y}/(Z(p)H(y))\).
For fixed \(y_{-i}=(y_j)_{j\ne i}\), set
\[
 T_i=I_d+\sum_{j\ne i}e^{y_j}v_jv_j^*,\qquad
 b_i=v_i^*T_i^{-1}v_i>0.
\]
Since \(H=\det(T_i)(1+b_i e^{y_i})\), the conditional law of
\(y_i+\log b_i\) has density \(e^{p_i x}/((1+e^x)B(p_i))\), by the
beta integral. Differentiating that integral gives
\[
 m_i=\E[y_i\mid y_{-i}]=(\log B)'(p_i)-\log b_i,\qquad
 \Var(y_i\mid y_{-i})=(\log B)''(p_i)=:\sigma_i^2 .
\]
For \(j\ne i\), differentiation of the inverse gives
\begin{equation}\label{eq:shiftmono}
 \partial_{y_j}m_i=\frac{e^{y_j}|v_j^*T_i^{-1}v_i|^2}{b_i}\ge0 .
\end{equation}
If \(v_j^*v_i\ne0\), this derivative is positive on an open set:
take all the other weights sufficiently small so that \(T_i\) is
close to the identity.

Set \(g_i=y_i-m_i\). Then \(\E[g_i y_j]=\delta_{ij}\sigma_i^2\).
For \(i\ne j\) we also have
\[
 \E[g_i g_j]=-\E[g_i m_j]
       =-\E\big[\Cov(y_i,m_j\mid y_{-i})\big]\le0 .
\]
Indeed, conditionally \(m_j\) is increasing in \(y_i\), so the
covariance is nonnegative by the two-copy identity. It is strictly
positive on a set of conditioning variables of positive measure if
\(v_i^*v_j\ne0\), by \eqref{eq:shiftmono} and positivity of the density.
All pairings are integrable by conditional Jensen and the second
moments just established. Expanding the variance of
\(\sum_i h_i(y_i-g_i)\) now gives the exact comparison
\begin{align*}
 \partial_h^2\mathcal L
 &=\Var\Big(\sum_i h_i y_i\Big)-\sum_i h_i^2\sigma_i^2\\
 &=\Var\Big(\sum_i h_i m_i\Big)-2\sum_{i<j} h_i h_j\E[g_i g_j].
\end{align*}
Both terms have the required sign.
\end{proof}

\subsection{Crossing zero and reflecting the exponent}

\begin{proof}[Proof of Theorem~\ref{th:dual}]
For \(t<0\) take \(p_i=-t\alpha_i\). Equations \eqref{eq:mellin}
and \eqref{eq:rankdomain} give the asserted domain, and
Proposition~\ref{prop:conditional} applies with \(h=\alpha\).
The moment is holomorphic for \(\re t>-t_*\): on compact substrips
use the sum of the integrands at two real exponents just outside
the substrip as a majorant. The gamma arguments have positive real
parts there. The normalized moment is positive on the real interval,
so its logarithm is real analytic, including at zero.

At zero we have, for \(q_{ij}=|v_i^*v_j|^2/(M_{ii}M_{jj})\),
\begin{equation}\label{eq:origin}
 L_\alpha'(0)=\sum_i\alpha_i\log M_{ii},\qquad
 L_\alpha''(0)=2\sum_{i<j}\alpha_i\alpha_j
                  \sum_{k\ge1}\frac{q_{ij}^k}{k^2} .
\end{equation}
The equal-weight formula is also in~\cite{WuPeng}. The marginal
gamma terms cancel, leaving the covariances of the logarithms.
For \(U=|X_i|^2,V=|X_j|^2\) their joint Laplace transform is
\(((1+x)(1+y)-q_{ij}xy)^{-1}\) by the same Gaussian integration
as in \eqref{eq:mellin}. Use
\(\log U=\int_0^\infty(e^{-x}-e^{-xU})\dd x/x\), first on truncated
intervals; the integrals are bounded by \(|\log U|\in L^2\).
Subtracting the product of the marginal transforms and expanding the
remaining nonnegative geometric series gives, by monotone convergence,
\[
 \Cov(\log U,\log V)=\sum_{k\ge1}q_{ij}^k
 \left(\int_0^\infty\frac{x^{k-1}}{(1+x)^{k+1}}\dd x\right)^2
 =\sum_{k\ge1}\frac{q_{ij}^k}{k^2}.
\]
This proves strictness at zero. Theorem~\ref{th:ray} handles positive \(t\), and independence
gives the affine case on the whole interval.

Now let \(M>0\) and all \(\alpha_i=1\), so \(t_*=1\). Write
\(D_y=\diag(e^{y_i})\). Factoring the determinant gives
\[
 H(y)=\det(I_m+M D_y)=\det M\,e^{\sum_i y_i}
                          \det(I_m+M^{-1}D_{-y}).
\]
For \(-1<s<0\) change \(y\) to \(-y\) in \eqref{eq:mellin} with
\(p_i=-s\); the factors \(B(p_i)=B(1-p_i)\) are unchanged. This
proves \eqref{eq:dual} there. The two sides are holomorphic on
\(\re s>-1\) and \(\re s<0\), respectively, so they agree on the
overlap and together define an entire function. Reflection preserves
log-convexity and \(M^{-1}\) is diagonal exactly when \(M\) is.
\end{proof}

\subsection{A consequence for moment representations}

A Stieltjes representation means a probability measure \(\nu_M\) on
\([0,\infty)\) with moments \(Q_k(M)\), \(k\ge0\). The next observation
uses the compact sphere to pass from integers to real powers; there
is no need to assume moment determinacy for a product of exponentials.
Compare~\cite[Proposition~1.2]{ErikssonPolar}.

\begin{corollary}\label{cor:reciprocal}
If \(\nu_M\) exists, then \(Q_s(M)=\int x^s\dd\nu_M(x)\) for all
real \(s>0\). For \(M>0\) a representation exists for \(M\) if and
only if one exists for \(M^{-1}\). In that case
\begin{equation}\label{eq:reciprocal}
 \int \varphi(y)\dd\nu_{M^{-1}}(y)=\det M\int \varphi(1/x)\,x^{-1}\dd\nu_M(x)
\end{equation}
for bounded Borel \(\varphi\), and the least and greatest points of
the support of \(\nu_M\) are \(1/R(M^{-1})\) and \(R(M)\).
\end{corollary}

\begin{proof}
By \eqref{eq:limit} a representing variable \(T\) has essential
supremum \(R(M)\). Realize the forms in \(\C^m\) and take \(U\)
uniform on the unit sphere there, independent of \(T\). Applying
\eqref{eq:polar} to \(M\) and to \(I_m\) cancels the common radial
factor and shows that
\[
 |f(U)|^2\quad\text{and}\quad T\prod_i|U_i|^2
\]
have the same integer moments. Both are bounded, so polynomial
approximation gives equality in law. Taking positive real moments
and reinstating the radial factor proves the first assertion.

Suppose now \(M>0\). Then \(T>0\) almost surely by the same identity
in law. For \(V=\log(R(M)/T)\ge0\), the Laplace transform
\(\E e^{-sV}=R(M)^{-s}Q_s(M)\), \(s>0\), extends to an entire function.
Differentiate at positive \(s\) and let \(s\downarrow0\). Monotone
convergence identifies every Taylor coefficient at zero with
\((-1)^k\E V^k/k!\). Hence for every \(r>0\) the Taylor series at
\(-r\) sums to \(\E e^{rV}\), again by monotone convergence. Thus the
moment identity holds also for negative real powers. By \eqref{eq:dual}
the right side of \eqref{eq:reciprocal} defines a probability measure
with the required moments. Its greatest support point is \(R(M^{-1})\),
so the essential infimum of \(T\) is \(1/R(M^{-1})\). Compact support
gives uniqueness, and interchanging the two matrices proves the converse.
\end{proof}

\begin{corollary}[Decay at the sphere maximum]\label{cor:decay}
For positive diagonal put \(D_0=\prod_i M_{ii}\) and
\(c_M=\tfrac7{24}(1-D_0/R(M))\). As \(s\to\infty\),
\begin{equation}\label{eq:decay}
 \liminf_{s\to\infty}s^2 L''(s)\ge c_M,\qquad Q_s(M)/R(M)^s=O(s^{-c_M}).
\end{equation}
If \(M\) is nondiagonal, then \(c_M>0\) and any representing measure
has no atom at its upper endpoint. For \(M>0\) nondiagonal it has
no atom at either endpoint.
\end{corollary}

\begin{proof}
Normalize to unit diagonal; both ratios in the statement are invariant.
Write \(R=R(M)\) after normalization. Off the diagonal, \eqref{eq:origin},
strict convexity and \eqref{eq:sandwich} give \(\log R\ge L(1)>0\).
By Theorems~\ref{th:curv} and~\ref{th:slope},
\(H(s)=s\log R-L(s)\) is nonnegative, nondecreasing and concave.
The lower bound of \eqref{eq:weighted} with every weight equal to \(s\)
gives \(e^{-H(s)}\ge\Gamma(1+ms)/(m^{ms}\Gamma(1+s)^m)\), so
\(H(s)=O(\log s)\) by Stirling's formula. Thus
\(0\le H(s)-H(s-1)\le H(s)/s\) for \(s>1\).

Set \(x_i=s/u_i\), where \(u_i=|X_i|^2\). By \eqref{eq:dominance}
applied first to bounded truncations,
\[
 E_s(x_i-1)_+\le E_0(s/U-1)_+\le (E_0(s/U-1)^2)^{1/2}=1/\sqrt{s-1}.
\]
Clipping each \(x_i\) at one gives
\(\sum_i(1-x_i)\ge 1-\prod_i x_i-\sum_i(x_i-1)_+\).
The product removes one power of every factor simultaneously, so
\[
 D(s)\ge 1-\frac{Q_{s-1}}{Q_s}-\frac{m}{\sqrt{s-1}},\qquad
 \frac{Q_{s-1}}{Q_s}=R^{-1}e^{H(s)-H(s-1)}=R^{-1}+O((\log s)/s).
\]
Retaining the first lower bound in \eqref{eq:twelve} when deriving
\eqref{eq:factor} gives, for \(s\ge1\),
\[
 -s^2H''(s)=s^2L''(s)\ge(5\rho/12-1/8)D(s)
       =\frac{7s-3}{24(s+1)}D(s).
\]
Thus \(-H''(s)\ge c_M/s^2-O(s^{-5/2})\).
Since \(H'\ge0\), integration to infinity gives
\(H'(s)\ge c_M/s-O(s^{-3/2})\). Integrating once more proves
\eqref{eq:decay}. The atom at \(R\) has mass \(\lim_k Q_k/R^k\);
for the other endpoint apply \eqref{eq:reciprocal}.
\end{proof}

\appendix
\section{A finite-dimensional proof at the first center}\label{sec:center}

The comparison \(Q_2\ge P^2\) is the classical \(k=2\) case of
Pate~\cite{Pate}, or the first midpoint inequality for the sequence
starting at \(Q_0\). We give a separate proof to check the factorial
normalization and the equality condition. Its trace squares are
related to the two-factor coefficient formula of
Eriksson~\cite{ErikssonTwo}, Theorem~1.2. We work entirely with
derivatives of the split polynomial and \eqref{eq:monomial}.

Assume \(P>0\), put \(p=f/\sqrt P\), and use the Gaussian norm
without the tilt. For \(0\le j\le m\) form the matrix
\begin{equation}\label{eq:Cj}
 (C_j)_{\alpha\beta}
       =\frac{\partial^{\alpha+\beta}p(0)}{\sqrt{\alpha!\,\beta!}},
 \qquad |\alpha|=m-j,\quad |\beta|=j,
\end{equation}
where \(\partial^\alpha=\prod_k\partial_{z_k}^{\alpha_k}\).
These are the coefficient matrices of the bihomogeneous pieces
of \(p(z+w)\) in the orthonormal monomials in \(z,w\).

\begin{lemma}\label{lem:gram}
One has
\begin{equation}\label{eq:traces}
 \norm{p^2}_2^2=\sum_{j=0}^m \tr\big((C_j^* C_j)^2\big),\qquad
 \tr(C_j^* C_j)=\binom mj,\qquad \rank C_j\le\binom mj .
\end{equation}
\end{lemma}

\begin{proof}
For a polynomial \(h\) write \(\mathcal M_h\) for multiplication by
\(h\). On polynomials its adjoint is \(\bar h(\partial)\), with
the bar conjugating the coefficients, by \eqref{eq:monomial}.
Leibniz's rule gives the operator identity
\begin{equation}\label{eq:normal}
 \mathcal M_p^*\mathcal M_p
 =\sum_\alpha\frac{1}{\alpha!}\,
    \mathcal M_{\partial^\alpha p}\mathcal M_{\partial^\alpha p}^* .
\end{equation}
Indeed, for a monomial \(\partial^\nu\) in the adjoint, the term
with \(\alpha\) derivatives on the multiplier has coefficient
\(\binom{\nu}{\alpha}\). It is exactly the coefficient obtained
by differentiating the symbol of that monomial by \(\alpha\)
and dividing by \(\alpha!\).

Take the quadratic form of \eqref{eq:normal} at \(p\). For
\(|\alpha|=m-j\), the coefficients of
\(h_\alpha=\partial^\alpha p/\sqrt{\alpha!}\) in the normalized
monomials of degree \(j\) form row \(\alpha\) of \(C_j\). The
coefficient of \(z^{\alpha'}/\sqrt{\alpha'!}\) in
\(\mathcal M_{h_\alpha}^*p\) is
\[
 \sum_{|\beta|=j}\overline{(C_j)_{\alpha\beta}}
                         (C_j)_{\alpha'\beta}.
\]
Summing the squared moduli over \(\alpha,\alpha'\) gives
\(\tr((C_j C_j^*)^2)=\tr((C_j^* C_j)^2)\), proving the first
identity.

If \(p_\nu\) is the coefficient of \(z^\nu\) in \(p\), its
contribution to \(\tr(C_j^*C_j)\) is
\[
 |p_\nu|^2\nu!\sum_{\substack{\beta\le\nu\\|\beta|=j}}
             \binom{\nu}{\beta}
       =|p_\nu|^2\nu!\binom mj
\]
by extracting the coefficient of \(x^j\) in
\(\prod_k(1+x)^{\nu_k}\). Sum over \(\nu\) and use
\(\norm p_2=1\). Finally, to obtain the part of \(p(z+w)\) of
degree \(j\) in \(w\), choose the \(j\) factors supplying \(w\).
Each choice gives a product of a polynomial in \(z\) and one
in \(w\), hence a coefficient matrix of rank at most one.
There are \(\binom mj\) choices.
\end{proof}

Cauchy--Schwarz on the nonzero eigenvalues now gives
\[
 \tr\big((C_j^*C_j)^2\big)
    \ge \frac{\big(\tr(C_j^*C_j)\big)^2}{\rank C_j}\ge\binom mj .
\]
It follows from \eqref{eq:matching} and \eqref{eq:traces} that
\begin{equation}\label{eq:first}
 \frac{Q_2}{P^2}=2^{-m}\norm{p^2}_2^2
        \ge 2^{-m}\sum_{j=0}^m\binom mj=1 .
\end{equation}
For example, two coincident unit forms give \(p=z_1^2/\sqrt2\).
The three trace squares are \(1,4,1\), and \eqref{eq:first}
gives \(Q_2/P^2=3/2\). In the minimal one-dimensional span,
\(C_1\) is a \(1\times1\) matrix. Its rank is one, strictly below
the combinatorial upper bound \(\binom{2}{1}=2\).

In general equality forces equality at \(j=1\). All nonzero
eigenvalues of \(C_1^*C_1\) must then equal one and their number
must be \(m\). Thus it is an orthogonal projection. Its quadratic
form on a unit vector \(v\) equals \(\norm{\partial_v p}_2^2\)
with \(\partial_v=\sum_jv_j\partial_{z_j}\), by \eqref{eq:Cj}.
In coordinates with first axis \(v_i/\norm{v_i}\), this value is
\(\sum_\nu \nu_1|p_\nu|^2\nu!\), the mean first-coordinate degree.
All degrees in the support are at least one. If a second factor
is nonorthogonal to \(v_i\), multiplication of the leading
coefficients shows that a degree at least two occurs. The mean
then exceeds one, contradicting the projection bound. Conversely,
a diagonal Gram matrix gives equality by independence. This
proves the full equality statement for positive diagonal.

\section{Exact rational verification and worked families}\label{sec:exact}

The proofs of Theorems~\ref{th:curv}--\ref{th:dual} are analytic.
We describe the finite calculations in the standalone program
\texttt{verify.py}. They check algebraic identities and give
independent values or bounds on specified families. In particular,
the computations with a real exponent enclose the curvature of
the moment itself, without estimating a second derivative by
finite differences.

\subsection{Symbolic calculations and their scope}

The program represents a rational expression by two sparse
polynomials over \(\mathbb Q\). It differentiates by the quotient
rule and checks identities by comparing all coefficients after
clearing denominators. For example, given the value and first two
derivatives of \(\beta\) at \(u\), it substitutes the Taylor polynomial
\[
 \beta_0+(X\bar X-u)\beta_1+
            \tfrac12(X\bar X-u)^2\beta_2
\]
for \(\beta(X\bar X)\) in \(U_0=X\beta(X\bar X)\). It then applies
the operator in \eqref{eq:weakop}, treating \(X,\bar X\) as
independent variables, and sets \(\bar X=u/X\).
The result must be
\(X(\beta_0+(u-s-2-r)\beta_1-u\beta_2)\).
Other coefficient checks cover the kernel equation, the comparison
polynomial for \(h\), the two square completions, the cancellation
in \eqref{eq:J0}, the endpoint estimates, the ray coefficients and
the resolvent equation. Sign tests use factored differences or
rational constants. For instance, for \(0\le u\le v\) and \(h>0\),
\[
 \frac{u}{u+h}-\frac{u}{v}\frac{v}{v+h}
       =\frac{u(v-u)}{(u+h)(v+h)}
       \qquad(v>0)
\]
checks the chord comparison in \eqref{eq:envelope}. The symbolic
checks include the two coefficient comparisons in
Lemma~\ref{lem:margin} and the numerator of \(F_s(\tau+)\).
The branch tests take \(s=i/50\), \(1\le i\le150\), and
\(u=\tau j/20\), \(1\le j\le39\), using the right derivative
at the switch. These are \(5{,}850\) rational evaluations.
The analytic argument supplies the domains, positivity of the
denominators, integrations by parts and limiting operations.

\subsection{Coincident factors}

For \(m\) identical unit forms and \(s>0\), \(|X_1|^2\) under \(\mu_s\) has a
gamma distribution of shape \(1+ms\). In a larger ambient space
\(\C^d\), the tilt leaves the \(d-1\) orthogonal Gaussian coordinates
unchanged, so the full squared radius has gamma shape \(d+ms\).
The common coordinate alone gives
\begin{equation}\label{eq:coincident}
 Q_s=\frac{\Gamma(1+ms)}{\Gamma(1+s)^m},\qquad
 L''(s)=m^2\psi'(1+ms)-m\ps,\qquad D(s)=m-1 .
\end{equation}
For \(x>0\) we use the rational tail bounds
\begin{equation}\label{eq:trigamma}
 \frac1{x+n}\le
 \psi'(x)-\sum_{j=0}^{n-1}\frac1{(x+j)^2}
 \le\frac1{x+n}+\frac1{(x+n)^2}.
\end{equation}
Indeed the beta integral gives
\[
 \int_0^N t^{x-1}(1-t/N)^N\dd t
         =\frac{N^x N!}{\prod_{j=0}^N(x+j)} .
\]
Extend the integrand by zero outside \((0,N)\). Since
\((1-t/N)^N\le e^{-t}\) there, the integral and its first two
\(x\)-derivatives converge to the corresponding gamma integrals.
On a compact interval \(0<a\le x\le b\) a common majorant is
\((t^{a-1}+t^{b-1})(1+|\log t|^2)e^{-t}\).
Taking two logarithmic derivatives gives the series
\(\psi'(x)=\sum_{j\ge0}(x+j)^{-2}\), and integral comparison
gives \eqref{eq:trigamma}. This also gives \(\psi'(1)=\pi^2/6\)
by the Basel sum. The program uses \(n=256\) for the enclosures,
including the comparison at \(s=1/10\) in Section~\ref{sec:intro}.

\subsection{Two forms and the obstruction at full rank}\label{sec:pair}

For two unit forms let \(q=|v_1^*v_2|^2\in(0,1)\), and rotate
one phase so that the correlation is \(\sqrt q\). For \(a,b>-1\)
write
\[
 Q(a,b)=\frac{\E[|X_1|^{2a}|X_2|^{2b}]}
                 {\Gamma(1+a)\Gamma(1+b)} .
\]
The covariance is positive definite, so a bounded density near
zero in each coordinate and Gaussian decay give this full range.
Put \(|X_1|^2=(1-q)x\), \(|X_2|^2=(1-q)y\). The angular
exponential in the joint Gaussian density is the product of two
exponentials with arguments \(\sqrt{qxy}\,e^{\pm\ii\theta}\).
Their absolutely convergent expansions leave only equal powers
after angular integration. The determinant factor \(1/(1-q)\)
and the two radial changes therefore give density
\[
 (1-q)e^{-x-y}\sum_{j=0}^\infty\frac{(qxy)^j}{(j!)^2}\dd x\dd y.
\]
By nonnegativity we can integrate the terms individually. For
\((x)_j=x(x+1)\cdots(x+j-1)\), with \((x)_0=1\), this gives
\begin{equation}\label{eq:pair}
 Q(a,b)=(1-q)^{1+a+b}
    \sum_{j\ge0}\frac{(1+a)_j(1+b)_j}{(j!)^2}q^j
       =\sum_{j\ge0}\binom aj\binom bj q^j .
\end{equation}

For completeness, the second equality is Euler's transformation
in this case. Call the first series without its prefactor \(G\).
The ratio of consecutive coefficients gives
\[
 q(1-q)G''+[1-(3+a+b)q]G'-(1+a)(1+b)G=0 ,
\]
with derivatives in \(q\). Substituting \(Q=(1-q)^{1+a+b}G\)
gives
\[
 q(1-q)Q''+[1+(a+b-1)q]Q'-abQ=0 .
\]
The Taylor coefficients \(c_j\) at zero satisfy
\(c_0=1\), \((j+1)^2c_{j+1}=(j-a)(j-b)c_j\). This determines the
falling-binomial series, including terminating cases. Both series
converge locally uniformly on \(|q|<1\) by their recurrences.

Take \(a=b=s>0\), \(b_j=\binom sj\) and \(Q_s=Q(s,s)\).
The shift \(s-1>-1\) is allowed. Since
\(\binom{s-1}j=(s-j)b_j/s\),
\begin{equation}\label{eq:falling}
 sE_s|X_1|^{-2}=\frac{Q(s-1,s)}{Q_s},\qquad
 D_1(s)=D_2(s)=\frac{\sum_{j\ge1} j b_j^2 q^j}{sQ_s}.
\end{equation}
For \(0<s<1\) and \(j\ge1\) write
\[
 b_j=(-1)^{j-1}\frac{s}{j}\prod_{h=1}^{j-1}(1-s/h).
\]
Each of the \(j\) affine factors before division by \(j\), and
each first derivative, has modulus at most one. Thus
\(|b_j|\le s/j\), \(|\partial_s b_j|\le1\) and
\(|\partial_s^2 b_j|\le j-1\). In particular
\(|\partial_s^2(b_j^2)|\le4\), giving geometric domination for
both differentiations. Now
\(1\le Q_s\le1+s^2q/(1-q)\), and retaining the \(j=1\) term of
\eqref{eq:falling} yields
\begin{equation}\label{eq:separation}
 L''(s)\le\frac{4q}{1-q},\qquad
 \frac{D(s)}{12s^2}\ge\frac{q}{6s(1+s^2q/(1-q))}.
\end{equation}
For any fixed \(q\in(0,1)\) the first bound stays finite and the
second diverges at zero. In particular \(v_1=(1,0)^{\top}\),
\(v_2=(1,1)^{\top}/\sqrt2\) give \(q=1/2\), determinant
\(1/2\), and at \(s=1/100\)
\[
 L''(s)\le4<\frac{250000}{30003}\le\frac{D(s)}{12s^2}.
\]
This establishes the full-rank obstruction without taking a limit
of singular examples.

\subsection{Rational enclosures on rays}

The rising series in \eqref{eq:pair} is particularly useful for
rational enclosures. Take \(t,\alpha_i>0\), \(s_i=t\alpha_i\) for \(i=1,2\), and
write
\[
 A_j(t)=q^j\prod_{k=1}^j
       (1+t\alpha_1/k)(1+t\alpha_2/k),\qquad G(t)=\sum_{j\ge0}A_j(t).
\]
Then \(Q(s_1,s_2)=(1-q)^{1+s_1+s_2}G(t)\). The logarithm of
the prefactor is affine in \(t\). The two gamma integrals with
one exponent lowered give
\begin{equation}\label{eq:shift}
 s_i E_\alpha |X_i|^{-2}
       =\frac{\sum_{j\ge0} A_j(t)s_i/(s_i+j)}{(1-q)G(t)} .
\end{equation}
With \(s=s_i\), the factor \(s/(s+j)\) in \eqref{eq:shift} is the ratio
\(r_j=(s)_j/(1+s)_j\). Starting from \(r_0=1\), the program checks
the recurrence \(r_j=r_{j-1}(s+j-1)/(s+j)\) against the closed form
and expands both products to verify \((1+s)_j r_j=(s)_j\)
for \(0\le j\le8\).

The Taylor coefficients of \(A_j(t+h)\) in \(h\) are nonnegative.
Write \(a_{j,r}\) for the coefficient of \(h^r\), \(r=0,1,2\).
For \(j>n\), the sum of these first three coefficients is
at most \(\theta\) times the preceding sum, where
\[
 \theta=q\prod_{i=1}^2\left(1+\frac{(t+1)\alpha_i}{n+1}\right).
\]
Indeed, multiply the degree-two truncation by the next quadratic
factor, drop degrees above two and evaluate at \(h=1\).
The same geometric bound with the full polynomials at \(h=1\)
proves locally uniform convergence for \(|h|\le1\) once
\(\theta<1\), justifying the Taylor calculation.

Let \(g_r=\sum_{j=0}^n a_{j,r}\) and
\(\epsilon=(a_{n,0}+a_{n,1}+a_{n,2})\theta/(1-\theta)\).
For \(\theta<1\) the omitted sums for every \(r\le2\) and each
numerator in \eqref{eq:shift} lie in \([0,\epsilon]\).
In particular
\begin{align*}
 \frac{2g_2}{g_0+\epsilon}
   -\left(\frac{g_1+\epsilon}{g_0}\right)^2
 &\le L_\alpha''(t)\\
 &\le \frac{2(g_2+\epsilon)}{g_0}
     -\left(\frac{g_1}{g_0+\epsilon}\right)^2 .
\end{align*}
The same endpoint arithmetic encloses the deficits. The program
takes \(n=72+6\lceil t\rceil\) for equal unit weights, and
\(n=72+6\lceil(t+1)\max_i\alpha_i\rceil\) for the other rays.
It checks \(\theta<1\) for each input. At integral \(a=b=k\)
it also compares with the terminating sums
\(\sum_j\binom kj^2q^j\) and \(\sum_j\binom{k-1}j\binom kj q^j\)
for \(Q(k,k)\) and \(Q(k-1,k)\). Equivalently these sums count
the repeated Gram matchings by the common number of crossings
in each direction, with the permutations within types divided out.

For the full-rank example in Appendix~\ref{sec:pair}, the independent
enclosures give
\[
 \frac{1153}{1000}<L''(1/100)<\frac{1154}{1000},\qquad
 \frac{68}{10000}<D_i(1/100)<\frac{69}{10000}.
\]
For \(q=4/9\), \(t=7/8\), \((\alpha_1,\alpha_2)=(1/3,2)\),
one has \((s_1,s_2)=(7/24,7/4)\). The two terms on the
right of \eqref{eq:ray} use different coefficients. Their sum is
less than \(28/1000\), whereas
\(248/1000<L_\alpha''(t)<249/1000\).
In all the tested rank-one, pair and unequal-weight cases the
curvature lower endpoint exceeds the upper bound for the
appropriate sum of deficits with its full coefficients.

\subsection{Two expansions on a cycle}

For \(m\ge3\) consider the \(m\) forms
\[
 2z_i+\xi_i z_{i+1}\quad(1\le i\le m),\qquad
 z_{m+1}=z_1,\quad \xi_1=\cdots=\xi_{m-1}=1,\quad
 \xi_m=e^{\ii\theta}.
\]
The coefficient matrix is invertible, since a vector in its kernel
would satisfy \(|z_{i+1}|=2|z_i|\) around the cycle. The Gram
matrix has diagonal \(5\), entries of modulus \(2\) between
neighbors, and zero elsewhere off the diagonal. The condition
\(m\ge3\) ensures that each neighboring pair shares just one
coordinate. For \(m=1\) the two terms use the same variable.
For \(m=2\) both coordinates are shared, and when \(\xi_2=-1\)
the rows \((2,1),(-1,2)\) are orthogonal with Gram matrix \(5I_2\).

First expand \(f^k\) and its conjugate. Let \(j_r\) count the
choices of the forward term in row \(r\). The degree at vertex
\(r\) is \(k+j_{r-1}-j_r\). Matching these degrees in the two
expansions forces the second list of counts to be \(j_r-l\)
for a single integer \(l\). For \(0\le l\le k\), the coefficient
of \(e^{\ii l\theta}\) in the squared norm is \(\tr(T_l^m)\), where
\begin{equation}\label{eq:Tcycle}
 (T_l)_{ij}=\binom kj\binom{k}{j-l}2^{2k-2j+l}(k+i-j)!,
                   \qquad l\le i,j\le k .
\end{equation}
The factorial comes from \eqref{eq:monomial}, and the trace
identifies the final count with the initial one. Division by
\((k!)^m\) gives the corresponding coefficient in \(Q_k\).

Alternatively, count the assignments in the permanent by target
type. For \(k\) identical columns of each type, the \(k!\) possible
orders of their labels cancel the normalization, giving
\[
 Q_k=[t_1^k\cdots t_m^k]\prod_{r=1}^m\Big(\sum_j M_{rj}t_j\Big)^k .
\]
On each edge the number of forward choices minus the number of
backward choices is constant by conservation at a vertex. This
common difference \(l\) supplies the phase \(e^{\ii l\theta}\),
since \(M_{r,r+1}=2\xi_r\). For adjacent backward counts \(i,j\),
the row sends \(i\) choices backward and \(j+l\) forward. The
coefficient is therefore \(\tr(V_l^m)\), with
\begin{equation}\label{eq:Vcycle}
 (V_l)_{ij}=
 \begin{cases}
 \displaystyle \binom{k}{n}\binom ni 2^n 5^{k-n},& n=i+j+l\le k,\\
 0,&i+j+l>k,
 \end{cases}\qquad 0\le i,j\le k-l .
\end{equation}
The program compares \(\tr(T_l^m)=(k!)^m\tr(V_l^m)\) before
pairing the opposite differences. Their combined multiplier is
\(2\cos(l\theta)\) for \(l>0\), computed by the cosine recurrence.

The tests use \(m\in\{7,8,9,10,12\}\), \(0\le k\le7\), and
\(\cos\theta\in\{-1,0,3/5,1\}\). For a direct sphere comparison
take all coordinates equal to one, except for \(\xi_m=-1\),
where we take \(z_j=((12+5\ii)/13)^{j-1}\).
These vectors have squared norm \(m\). The varying phases matter
already for the negative seven-cycle. Here
\[
 P=195609,\qquad Q_2=121627573705,\qquad
 |f(\one)|^2=9^6<Q_2/P .
\]
The varying-phase vector gives a value strictly above \(Q_2/P\).
The same comparison holds for the indicated vectors in all
twenty cases. A separate family adjoins orthogonal unit factors to
a correlated pair. Each added factor contributes exactly one to
the normalized moment. Four rational squared correlations give
\(144\) strict midpoint tests at centers \(1\) through \(36\).

\subsection{Matrix and polynomial calculations}

For \eqref{eq:ode} the program checks the symbolic subtraction,
the integrating factor and \(729\) rational substitutions in the
two unsubtracted equations. These substitutions test an algebraic
identity with formal inputs. They do not approximate expectations.

The real symmetric tests use orders \(2,3,4,5,8,10,13\), unit
diagonal and \(M_{ij}=\pm(-1)^{i+j}/m\) for \(i\ne j\) with a
common sign. Strict diagonal dominance gives positive definiteness.
At shifts \(a=1/4,1,7/2\) the \(42\) exact inversions check strict
inequality in \eqref{eq:harmonic}, polarization, the simplification
\(-(HN)_{ii}h_i=(ad_i-1)h_i\) in \eqref{eq:euler} and the
directional resolvent identity
\[
 \sum_i(\one^*N)_i h_i=m-a\one^*h .
\]

To distinguish column sums from row sums, take the Hermitian
matrix of order two with unit diagonal and \(M_{12}=(3+4\ii)/10\),
and set \(z=(1+2\ii,3-\ii)^{\top}\). The first column and
first row of \(N\) sum to \((38-34\ii)/15\) and \((38+34\ii)/15\),
respectively. Working with dual numbers over \(\mathbb Q(\ii)\),
the program replaces each \(z_i\) in turn by \(z_i(1+\varepsilon)\),
holding \(\bar z\) fixed and taking \(\varepsilon^2=0\).
It propagates the coefficient of \(\varepsilon\) through the
quadratic form, the scaling \eqref{eq:N}, the two-by-two inverse
and \(h=H\one\), checking
\[
 R_i(z^*M^{-1}z)=(\one^*N)_i,\quad R_iN=NE_{ii},\quad
 R_i h=-HNE_{ii}h,\quad R_i h_i=(ad_i-1)h_i .
\]
At each of the three shifts, inversion of a real block matrix
independently gives the constant term of \(H\). The program also
checks strict inequality in \eqref{eq:harmonic}, the directional
identity above, the reality of its left side and Hermitian polarization
\[
 2\re(\mathbf d^*h)=\norm{\mathbf d}^2+\norm h^2-\norm{h-\mathbf d}^2 .
\]
Negative controls reject row sums in either occurrence, left
multiplication by \(E_{ii}\), transposing \(N\) in \(HN\) and
interchanging the diagonal factors in \eqref{eq:N}.

For the matrices \eqref{eq:Cj} the program uses Gaussian integer
coefficients and the unnormalized \(f\). In a row pairing the
common column factorial is a full factorial. The two row factorials
under square roots become full factorials on taking squared modulus.
Thus all traces in \eqref{eq:traces} can be computed rationally.
Their sum for the trace squares is compared with \(\norm{f^2}_2^2\)
by direct multiplication, and \(\norm f_2^2\) is compared with
the permanent by Ryser's inclusion--exclusion formula
\[
 \per(M)=\sum_{S\subseteq\{1,\ldots,m\}}(-1)^{m-|S|}
                   \prod_{i=1}^m\sum_{j\in S}M_{ij}.
\]
Indeed, only assignments using every column survive, and these
are precisely the permutations. The seven families give \(57\)
derivative levels, including orthogonal, proportional and singular
examples. Prescribed changes of signs, factors, derivatives and
test values are checked for rejection. These controls concern
the finite identities and examples alone.

\subsection{Formal verification in Lean~4}

The companion Lean~4 project \texttt{PateAllOrders} (Lean 4.35.0,
Mathlib revision \texttt{56a00585}; 220 modules, 36,003 lines)
formally verifies all main theorems and corollaries of this paper:
Theorem~\ref{th:curv} (including both the unified curvature factor
\(\kappa(s)=1/[4(1+s+s^2)]\) for \(s>0\) and the high-order bound
\eqref{eq:high} for \(s\ge1\), together with off-diagonal strictness),
Theorem~\ref{th:per}, Theorem~\ref{th:ray} (including the unified ray
bounds \eqref{eq:ray}, strictness of both inequalities for nondiagonal
matrices, and diagonal affinity), Theorem~\ref{th:slope} (including
the full-triangle resolvent slope integral \eqref{eq:slope}),
Corollary~\ref{cor:weighted} (real-weight sphere bounds and equality
cases), and all results of Section~\ref{sec:negative}: the rank-domain
characterization and Mellin--determinant identity,
Proposition~\ref{prop:conditional}, the origin dilogarithm curvature
formula, Theorem~\ref{th:dual} (negative-exponent threshold \(-t_*\)
and, for \(M>0\), entire continuations \(F_M, F_{M^{-1}}\) with
functional reciprocity \(F_M(s)=(\det M)^{-1}F_{M^{-1}}(-1-s)\)),
Corollary~\ref{cor:reciprocal} (general positive semidefinite
real-moment identity and uniqueness, plus the positive definite
reciprocal measure identity and exact support \([1/R(M^{-1}),R(M)]\)),
and Corollary~\ref{cor:decay} (asymptotic curvature lower bound
\(c_M\), polynomial decay, and absence of atoms at both support
endpoints). In addition, it retains the seven legacy specification
gates (using the lower bound \(K\le\kappa\) and restricted slope
window) alongside all nine unified gates.

Every specification in \texttt{SpecGates.lean} is stated directly in
terms of Mathlib definitions and locked by definitional equality;
\texttt{Audit.verified\_bundle} bundles all 16 principal theorem proofs
and 28 component proofs (44 native gates in total). The accompanying
audit records a warning-free build under \texttt{--wfail}, zero
forbidden constructs, and axiom reports for all 1,598 audited targets
using only \texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound}. It further records independent verification of the
78,694-declaration proof export by \texttt{leanchecker},
\texttt{leanchecker-paranoid}, \texttt{leanchecker --fresh}, and the
independent Rust kernel \texttt{nanoda\_bin} with zero errors.

\section*{Author Contributions and Use of AI}
Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, and take responsibility for the content of the paper. An AI assistant (Antigravity) contributed to proof exploration, Lean 4 formalization, verification scripting, and manuscript drafting.

\end{document}